\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Fbar}{\overline{\mathbb{F}}_2}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\rhobar}{\bar\rho}
\newcommand{\Orth}{\mathrm{O}}
\DeclareMathOperator{\Sz}{Sz}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\GSp}{GSp}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\tr}{tr}

\begin{document}

\title[Suzuki groups as Galois groups over $\mathbb{Q}$]{Suzuki groups as Galois groups over $\texorpdfstring{\boldsymbol{\mathbb{Q}}}{Q}$}
\author{Manvir Jaswal}
\address{Toronto, Canada}
\email{manvirjaswal@icloud.com}
\urladdr{https://manvirjaswal.github.io}
\date{December 6, 2026}
\hypersetup{pdftitle={Suzuki groups as Galois groups over Q},pdfauthor={Manvir Jaswal},pdfkeywords={Inverse Galois problem, Suzuki groups, algebraic modular forms, mod 2 Galois representations, exceptional isogeny, Arthur's multiplicity formula}}

\begin{abstract}
We prove that the Suzuki group $\Sz(32)$ is the Galois group of an extension of $\mathbb{Q}$ unramified outside $2$ and $7$. For every odd $t$ there is an odd multiple $k$ of $t$, not determined by the proof, such that $\Sz(2^k)$ is a Galois group over $\mathbb{Q}$. For twenty-two explicit $n$, among them every odd $n$ from $7$ to $21$, the group $\Sz(2^n)$ occurs unramified outside $2$ and a prime $\ell$. These fields come from mod $2$ Galois representations of algebraic modular forms on a definite orthogonal group in five variables. A parity count on a definite orthogonal group in six variables, through the fixed points of a reflection and Arthur's multiplicity formula, shows that the exceptional isogeny of $\mathrm{Sp}_4$ in characteristic $2$ permutes the set of these representations that occur with odd multiplicity. By Lang's theorem, the images of the representations on cycles of odd length lie in Suzuki groups.
\end{abstract}

\maketitle
\contents

\section{Introduction}\label{sec:intro}

The Suzuki groups $\Sz(2^n)$, for odd $n\ge3$, are the finite simple groups fixed by the $n$-th power of an endomorphism of $\Sp_4$ in characteristic~$2$ whose square is the Frobenius over~$\F_2$ \cite[\S1]{Tits}. Zywina's list of the nonabelian simple groups of order at most $10^8$ not known to be Galois groups over $\Q$ contains $\Sz(8)$ and $\Sz(32)$ \cite{Zywina}. Chen showed that $\Sz(8)$ is a Galois group over $\Q$ if the parity, ABC and Chowla conjectures hold \cite[Thm.~5.7]{Chen}, and Biallas has since realized $\Sz(8)$ regularly over $\Q(s)$, by an extension with three branch points, with an explicit specialization to $\Q$ \cite[Thm.~1.1 and \S1]{Biallas}. We realize $\Sz(32)$ and infinitely many further Suzuki groups over $\Q$, with control of the ramification. The fields come from the mod~$2$ Galois representations of algebraic modular forms on a definite form of $\SO_5$. Our main result, \cref{thm:parity}, is that the exceptional isogeny of $\Sp_4$ in characteristic~$2$ permutes the set of these representations that occur with odd multiplicity.

\needspace{4\baselineskip}
\begin{theorem}\label{thm:sz32}
The Suzuki group $\Sz(32)$ is the Galois group of a Galois extension of $\Q$ unramified outside $\{2,7\}$.
\end{theorem}

Under the generalized Riemann hypothesis no Galois extension of $\Q$ with group $\Sz(2^n)$ is unramified at every odd prime. Indeed $\Sz(2^n)\subset\Sp_4(\F_{2^n})$ acts absolutely irreducibly on $\Fbar^4$, and Ghitza and Yamauchi show, under that hypothesis, that no irreducible representation $G_\Q\to\GSp_4(\Fbar)$ is unramified outside~$2$ \cite[Cor.~E]{GhitzaYamauchi}.

\begin{theorem}\label{thm:family}
\begin{enumerate}
\item\label{fam:a} Let $\ell$ be a prime with $\ell\equiv\pm1\pmod8$ and $\ell\equiv\pm2\pmod5$, let $d$ be an odd divisor of $\ell^2+1$ divisible by the largest power of $5$ dividing $\ell^2+1$, and let $N$ be the order of $1+\ell$ in $(\Z/d\Z)^\times/\langle\ell\rangle$. If $N$ is odd, there is an odd $s$ such that $\Sz(2^{Ns})$ is the Galois group of a Galois extension of $\Q$ unramified outside $\{2,\ell\}$.
\item\label{fam:b} For every odd $t\ge1$ there are a prime $\ell$ and an odd multiple $k$ of $t$ such that $\Sz(2^k)$ is the Galois group of a Galois extension of $\Q$ unramified outside $\{2,\ell\}$.
\end{enumerate}
\end{theorem}

In \ref{fam:a}, $1+\ell$ is invertible modulo $d$, as $\gcd(1+\ell,\ell^2+1)$ divides $2$. Part \ref{fam:b} comes from \ref{fam:a} with $d=5q$ for a prime $q$ modulo which $2$ has order $4N$ (\cref{ssec:proofB}). So $\Sz(2^n)$ is a Galois group over $\Q$ for infinitely many odd $n$; the proof does not determine $s$.

\begin{theorem}\label{thm:table}
For each pair $(\ell,n)$ in \cref{tab:pairs}, $\Sz(2^n)$ is the Galois group of a Galois extension of $\Q$ unramified outside $\{2,\ell\}$.
\end{theorem}

With \cref{thm:sz32} and Biallas's realization of $\Sz(8)$ \cite[Thm.~1.1 and \S1]{Biallas}, \cref{thm:table} shows that every $\Sz(2^n)$ with $n$ odd and $3\le n\le21$ is a Galois group over $\Q$.

\begin{table}[ht]
\caption{The pairs $(\ell,n)$ of \cref{thm:table}.}\label{tab:pairs}
\begin{tabular}{rl}
\toprule
$\ell$ & $n$\\
\midrule
$11$ & $15$\\
$17$ & $7,\ 21,\ 29,\ 63,\ 91,\ 175$\\
$19$ & $45,\ 675,\ 1125$\\
$23$ & $39,\ 57,\ 1027$\\
$31$ & $9,\ 1971$\\
$43$ & $11,\ 19,\ 127$\\
$47$ & $17,\ 789,\ 887$\\
$83$ & $13$\\
\bottomrule
\end{tabular}
\end{table}

Magaard and Savin realize $G_2(p)$ over $\Q$, for a set of primes $p$ of density at least $1/18$, from an algebraic modular form on the compact form of $G_2$ \cite[Thm.~8.3]{MagaardSavin}, and \cref{thm:sz32} is of that kind. \Cref{thm:family} has the shape of Wiese's theorem for the groups $\mathrm{PSL}_2$ over finite fields \cite[Thm.~1.1 and Cor.~1.2]{Wiese} and of Khare, Larsen and Savin's for symplectic and orthogonal groups and $G_2$ \cite[Thm.~1.2]{KLS1}, \cite[Thm.~1.2]{KLS2}: a prescribed local type forces a large image, over a field whose degree is not controlled. The difference is the target. A Suzuki group is the group of fixed points of an odd power of the exceptional isogeny $E$ of $\Sp_4$, which exists only in characteristic~$2$, and our images are reached through $E$. In \cite{KLS2} the analogous groups of type $G_2$ in characteristic~$3$, the Ree groups, are avoided by the choice of the local type (the proof of Theorem~11.3), and Dieulefait and Zenteno meet the Suzuki groups as possible images of mod~$2$ representations attached to $\GSp_4$ and exclude them with an auxiliary prime \cite[\S5.4]{DieulefaitZenteno}. Shestakov suggests looking for the graph-field symmetry of the Suzuki group on mod~$2$ Hecke modules for $\GSp_4$ \cite[\S6]{Shestakov}; \cref{thm:parity} is such a symmetry, for algebraic modular forms on the definite $\SO_5$.

\subsection*{The exceptional isogeny}
Let $F$ be the Frobenius endomorphism of $\Sp_4$ over $\F_2$, which squares the matrix entries in a symplectic basis. In characteristic~$2$ the group $\Sp_4$ has an isogeny $E$ with $E^2=F$, which exchanges the long and short root subgroups, and for odd $n$ the group $\Sz(2^n)$ is the group of fixed points of $E^n$ in $\Sp_4(\Fbar)$ \cite[\S1]{Tits}. On a maximal torus $E$ sends the eigenvalues $x^{\pm1},y^{\pm1}$ to $(xy)^{\pm1},(x/y)^{\pm1}$, so on characteristic polynomials it acts by
\begin{equation}\label{eq:E}
X^4+aX^3+bX^2+aX+1\ \longmapsto\ X^4+bX^3+a^2X^2+bX+1 .
\end{equation}
By the Lang--Steinberg theorem (\cref{sec:suzuki}), an absolutely irreducible representation $\rhobar\colon G_\Q\to\Sp_4(\Fbar)$ with $E^n\circ\rhobar\cong\rhobar$, $n$ odd, is conjugate to one with values in $\Sz(2^n)$. When $\rhobar$ comes from a form on $\SO_5$, a priori nothing makes $E\circ\rhobar$, whose traces are the coefficients $b$ in place of $a$, the representation of a modular form. That it is one when $\rhobar$ occurs with odd multiplicity, of a related type at one prime, is \cref{thm:parity}, and it comes from a parity count.

The fixed-point mechanism behind the count is Treumann and Venkatesh's \cite[(4.2.1)--(4.2.2)]{TV}: in characteristic~$2$, Tate cohomology compares a Hecke module with the functions on the fixed points of an involution, and the Hecke operators act through the Brauer homomorphism. They also state the corresponding map of dual groups for $(\SO_6,\SO_5)$ in characteristic~$2$ \cite[Thm.~12.1(iii) and (12.2.1)]{TV}. What we add is its use on a definite group at a level enlarged by a local involution, whose global stabilizers are not trivial, a count of multiplicities modulo~$2$, the reading of that count back on $\SO_5$ through Taïbi's multiplicity formula and a descent to $\GSp_4$, and the Suzuki descent. The isogeny $E$ appears in the reading back. An odd multiplicity on the definite $\SO_6$ forces a form whose standard parameter is, up to a character, the exterior square of a symplectic parameter of dimension four. Modulo~$2$ the line neighbor eigenvalue of that form is the trace of the exterior square, which for a symplectic parameter with characteristic polynomial $X^4+aX^3+bX^2+aX+1$ is $b$, the coefficient that $E$ puts in place of $a$ in \eqref{eq:E}.

Our theorems use Arthur's endoscopic classification for quasi-split classical groups \cite{Arthur}, through Taïbi's and Ishimoto's results for the inner forms that occur here \cite{Taibi,Ishimoto} and Gee and Taïbi's for the descent \cite{GeeTaibi}. By Atobe, Gan, Ichino, Kaletha, Mínguez and Shin, that classification is ``conditional only on the validity of the twisted weighted fundamental lemma'' \cite[abstract]{AGIKMS}; Halleck-Dubé proves that lemma in the generality Mœglin and Waldspurger's stabilization of the twisted trace formula requires, and concludes that the classification for quasi-split classical groups is thereby unconditional \cite[\S1.14]{HalleckDube}. The results of Taïbi and Ishimoto used here take as their global inputs that classification and the stabilization of the trace formula.

\subsection*{The parity theorem}
Let $\ell$ be an odd prime, $L$ an even positive definite lattice of rank~$5$ and determinant $2\ell$, and $G=\SO(L\otimes\Q)$, the form of $\SO_5$ over $\Q$ that is split at every prime other than $\ell$. For every prime $p\ne\ell$, $2$ included, $K_p=\SO(L\otimes\Z_p)$ is hyperspecial, and $K_\ell=\SO(L\otimes\Z_\ell)$ acts through $\Orth_4^-(\F_\ell)$ on the nondegenerate quotient of $L/\ell L$, a quadratic space of dimension~$4$ and minus type. Let $T\subset\SO_4^-(\F_\ell)$ be a maximal torus of order $\ell^2+1$; it is cyclic. For a character $\theta$ of $T$ with $\theta^2\ne1$, the Deligne--Lusztig representation $-R_T^\theta$ is irreducible and cuspidal, and its induction $\tau_\theta$ to $\Orth_4^-(\F_\ell)$ is irreducible of degree $2(\ell^2-1)$; it depends only on the orbit of $\theta$ under $\theta\mapsto\theta^\ell$. Let $M_\theta$ be the space of functions $f\colon G(\Q)\backslash G(\A_f)\to\tau_\theta$ with $f(gk)=\tau_\theta(k_\ell)^{-1}f(g)$ for $k\in\prod_pK_p$. For $p\nmid2\ell$ let $T_1(p)$ and $T_2(p)$ be its Hecke operators of $p$-neighbors along isotropic lines and isotropic planes, normalized in \cref{sec:forms}. They commute and are self-adjoint, and their eigenvalues are algebraic integers. The parameter of an eigensystem is a cuspidal symplectic representation of $\GL_4(\A_\Q)$ (\cref{prop:general}, from Ishimoto's classification \cite[Thms.~3.12--3.14]{Ishimoto} and a congruence with forms of regular weight), and Barnet-Lamb, Gee, Geraghty and Taylor attach to it \cite[Thm.~2.1.1]{BLGGT} a representation $\rho\colon G_\Q\to\GL_4(\overline{\Q}_2)$, unramified outside $2\ell$, with
\begin{equation}\label{eq:Hp}
\det\bigl(X-\rho(\Frob_p)\bigr)=X^4-T_1(p)X^3+\bigl(pT_2(p)+p^3+p\bigr)X^2-p^3T_1(p)X+p^6\qquad(p\nmid2\ell)
\end{equation}
for a geometric Frobenius element $\Frob_p$ (\cref{sec:forms}). We fix an embedding $\Qbar\to\overline{\Q}_2$. Modulo~$2$ the polynomial \eqref{eq:Hp} is $X^4+aX^3+bX^2+aX+1$, with $a$ and $b$ the reductions of $T_1(p)$ and $T_2(p)$.

A mod~$2$ eigensystem is a family $\lambda=(a_p,b_p)_{p\nmid2\ell}$ of pairs in $\Fbar$, and following \eqref{eq:E} we put $E\lambda=(b_p,a_p^2)_{p\nmid2\ell}$. Let $h_\theta(\lambda)$ be the number of eigensystems of $M_\theta$, counted with multiplicity, whose eigenvalues $T_1(p)$ and $T_2(p)$ reduce to $a_p$ and $b_p$ for every $p\nmid2\ell$; each eigensystem of $M_\theta$ has multiplicity one (\cref{sec:forms}), so $h_\theta(\lambda)$ counts eigenforms. As \eqref{eq:Hp} reduces to $X^4+a_pX^3+b_pX^2+a_pX+1$, the eigensystems $\lambda$ with $h_\theta(\lambda)\ne0$ correspond one to one, by Chebotarev's theorem and the Brauer--Nesbitt theorem, to the semisimple representations $\rhobar_\lambda\colon G_\Q\to\GL_4(\Fbar)$ obtained by reducing the representations $\rho$.

\begin{theorem}\label{thm:parity}
Let $\ell\ge7$ be a prime and $\theta\ne1$ a character of $T$ of odd order. For every mod~$2$ eigensystem $\lambda$,
\[
h_{\theta^{1+\ell}}(E\lambda)\equiv h_\theta(\lambda)\pmod2 .
\]
\end{theorem}

Here $\theta^{1+\ell}$ again has odd order greater than one, since $1+\ell$ is prime to the odd part of $\ell^2+1$. We write $\vartheta=\theta^{1+\ell}$. The proof has five steps.
\begin{enumerate}[label=\textup{(\arabic*)},ref=\textup{(\arabic*)},leftmargin=2.2em]
\item\label{step:fixed} \emph{A reflection.} Let $r=1$ if $\ell\equiv3\pmod4$, and if $\ell\equiv1\pmod4$ let $r\equiv3\pmod4$ be an auxiliary prime that is not a square modulo $\ell$. Gluing $L$ to a vector $w$ of norm $2r$ gives an even lattice $M$ of rank~$6$ with $w^\perp=L$. The reflection $s_w$ in $w$ acts on the lattices of the genus of $M$ with a level structure at $\ell$, which we enlarge by a local involution, and so on the space $V$ of functions on this finite set with values in $\Fbar$. As $(1+s_w)^2=0$ and $1+s_w$ maps $V/\ker(1+s_w)$ isomorphically onto $\operatorname{im}(1+s_w)$, every operator $Y$ on $V$ commuting with $s_w$ has
\[
\tr(Y\mid V)=\tr\bigl(Y\mid\ker(1+s_w)/\operatorname{im}(1+s_w)\bigr).
\]
The quotient has the fixed points of $s_w$ as a basis; these are the lattices of the genus of $L$ with a level structure at $\ell$, and the line neighbor operators of $M$ act on the quotient as those of $L$, through the Brauer homomorphism \cite{TV}. We take for $Y$ the operator $T_1(p)$ composed with a projector to the type of $\vartheta$ at $\ell$, whose action on the quotient we read off from Broué and Michel's theorem on the Brauer map of the idempotents of Lusztig series \cite{BroueMichel}. For every $p\nmid2\ell r$ this gives the trace of $T_1(p)$ on $M_\vartheta$, modulo~$2$, as its trace on forms on $\SO(M\otimes\Q)$ whose component at $\ell$ contains the cuspidal representation attached to $\vartheta$ (\cref{sec:parity}).
\item\label{step:local} \emph{The local packet at $\ell$.} The component at $\ell$ of such a form is compactly induced from the cuspidal representation of $\SO_5(\F_\ell)$ attached to $\vartheta$, extended in one of two ways to the stabilizer of a vertex. Lust and Stevens's description of depth-zero packets \cite{LustStevens} gives its parameter, and by Xu's results \cite{Xu} the two extensions lie in different packets, of which only one occurs (\cref{sec:so6}).
\item\label{step:taibi} \emph{Taïbi's formula.} The group $\SO(M\otimes\Q)$ is compact at $\infty$ and quasi-split at every prime, so Taïbi's multiplicity formula \cite{Taibi} describes these forms. Parameters all of whose blocks have even dimension enter it twice, and the others that contribute are $\chi_D\oplus\Pi$, with $\chi_D$ the quadratic character of discriminant $-\ell r$ and $\Pi$ cuspidal orthogonal on $\GL_5$; so modulo~$2$ only these survive (\cref{sec:so6}).
\item\label{step:descent} \emph{Descent and return.} By Gee and Taïbi's results and Gan and Takeda's \cite{GeeTaibi,GanTakeda}, $\Pi$ descends to a cuspidal symplectic representation $\mu$ of $\GL_4(\A_\Q)$, whose parameter at $\ell$ has inertia characters $\theta^{\pm1},\theta^{\pm\ell}$, with $\wedge^2\mu=1\boxplus\Pi$. By Ishimoto's classification \cite{Ishimoto} $\mu$ comes from exactly one eigensystem of $M_\theta$, of multiplicity one, and each eigensystem of $M_\theta$ arises once in this way (\cref{sec:so6}).
\item\label{step:satake} \emph{Satake.} At $p\nmid2\ell r$ the line neighbor operator of $M$ has the eigenvalue $p^2\chi_D(p)+T_2(p)+1$ on the forms of $\chi_D\oplus\Pi$, where $T_2(p)$ is the plane neighbor eigenvalue of the eigensystem of $M_\theta$ attached to $\mu$. As $p^2\chi_D(p)+1$ is even, it reduces to $b_p$, the trace of $E\circ\rhobar$ at $\Frob_p$ by \eqref{eq:E}.
\end{enumerate}
Together, for every $p\nmid2\ell r$,
\[
\sum_\kappa h_\vartheta(\kappa)\tr\rhobar_\kappa(\Frob_p)\equiv\sum_\lambda h_\theta(\lambda)\tr(E\circ\rhobar_\lambda)(\Frob_p)\pmod2 ,
\]
the sums running over the eigensystems with $h_\vartheta(\kappa)\ne0$ and $h_\theta(\lambda)\ne0$, and comparing coefficients gives \cref{thm:parity} (\cref{ssec:proofparity}).

\subsection*{From the parity theorem to Suzuki groups}
Let $\theta\ne1$ have odd order $d$, and let $N$ be the order of $1+\ell$ in $(\Z/d\Z)^\times/\langle\ell\rangle$. As $M_\theta$ depends only on the orbit of $\theta$ under $\theta\mapsto\theta^\ell$, applying \cref{thm:parity} $N$ times shows that $E^N$, which is injective, permutes the set $X_\theta$ of mod~$2$ eigensystems $\lambda$ with $h_\theta(\lambda)$ odd; and $|X_\theta|\equiv\dim M_\theta\pmod2$. Each $\lambda\in X_\theta$ is the eigensystem of an absolutely irreducible $\rhobar_\lambda\colon G_\Q\to\Sp_4(\Fbar)$, and by \eqref{eq:E} the characteristic polynomials of $E\circ\rhobar_\lambda$ are given by $E\lambda$ (\cref{lem:residual}). \Crefrange{thm:sz32}{thm:table} follow in three more steps. At $\ell=7$, with $\theta$ of order $25$, $\theta^{1+\ell}=\theta^8$ and $N=5$; the spaces $M_\theta$ and $M_{\theta^8}$ are lines, and the mod~$2$ eigensystem $\lambda$ of $M_\theta$ has values in $\F_{32}$. By \cref{thm:parity} and a Galois conjugation, the one element of $X_{\theta^8}$ is both $E\lambda$ and $F^3\lambda$, with $F$ squaring the values, so $E^5\lambda=F^5\lambda=\lambda$, and the steps below give \cref{thm:sz32} (\cref{sec:sz32}).
\begin{enumerate}[label=\textup{(\arabic*)},ref=\textup{(\arabic*)},leftmargin=2.2em,start=6]
\item \emph{An odd period.} A cycle of odd length $s$ of $E^N$ on $X_\theta$ consists of eigensystems of least period $Ns$ under $E$, and it exists when $N$ and $\dim M_\theta$ are odd, as in \cref{thm:family}, by a formula for $\dim M_\theta$ (\cref{sec:sz32,sec:infinite}), while for \cref{thm:table} we find such cycles (\cref{sec:infinite}).
\item \emph{Lang.} With $n$ the least period, $\rhobar$ is conjugate into $\Sz(2^n)$ (\cref{lem:lang}); $n$ excludes the subfield subgroups, inertia of order $d$ the stabilizer of a point and the torus normalizer of order $2(2^n-1)$, and a quartic field or the trace at $3$ the other two (\cref{prop:image}).
\item \emph{Ramification.} The representation $\rhobar$ is unramified outside $\{2,\ell\}$, so the field it cuts out is a Galois extension of $\Q$ with group $\Sz(2^n)$, unramified outside $\{2,\ell\}$.
\end{enumerate}

\Cref{thm:family} does not name $n$ in advance; \cref{sec:infinite} says what is missing. \Cref{sec:suzuki} treats $E$, the Lang--Steinberg theorem and the subgroups of $\Sz(2^n)$, \cref{sec:forms} the forms and their Galois representations, \cref{sec:parity,sec:so6} the proof of \cref{thm:parity}, and \cref{sec:sz32,sec:infinite} the proofs of \crefrange{thm:sz32}{thm:table}.

\subsection*{Computations}
\Cref{thm:sz32,thm:family} use no machine computation. For \cref{thm:table} we computed, in Python with NumPy, PARI/GP and python-flint, and at $\ell=83$ also SageMath, the classes of the genus of $L$, found by $3$-neighbors and checked complete against the mass $(\ell^2-1)/5760$ of the proof of \cref{lem:dimension}, and the reductions modulo~$2$ of the operators $T_1(p)$ and $T_2(p)$ on the spaces $M_\theta$ of \cref{ssec:proofC}, for $p=3$ and, at $\ell=11,17,19,23,31$, $p=5$. What the proof uses from them is listed there: dimensions, restrictions of eigensystems to $\{3,5\}$, factors of characteristic polynomials and cycles of powers of $E$. The eigenvalues at $\ell=7$ in \cref{rem:sz32} were computed exactly in $\Z[\zeta_{25}]$, as sums of the character of $\tau_\theta$ over the isometries of determinant~$1$ from $L_0$ onto its $p$-neighbors, divided by $|\SO(L_0)|=120$, and reduced modulo~$2$. The programs and their outputs are deposited at Zenodo~\cite{Record}.

\section{Suzuki groups and the exceptional isogeny}\label{sec:suzuki}

This section is on the group side only.

\subsection{The isogeny}\label{ssec:isogeny}
Let $W=\Fbar^4$, with basis $e_1,\dots,e_4$ and the alternating form with $\langle e_1,e_4\rangle=\langle e_2,e_3\rangle=1$ and $\langle e_i,e_j\rangle=0$ for the other pairs $i<j$, and let $\Sp_4=\Sp(W)$. Write $e_{ij}=e_i\wedge e_j$. The contraction $c\colon\wedge^2W\to\Fbar$, $c(v\wedge w)=\langle v,w\rangle$, and the vector $\omega=e_{14}+e_{23}$ are invariant under $\Sp(W)$, and $c(\omega)=0$ as the characteristic is~$2$. The pairing $\wedge^2W\times\wedge^2W\to\wedge^4W=\Fbar e_{1234}$ is alternating in characteristic~$2$, its restriction to $\ker c$ has $\omega$ in its kernel, and on
\[
W'=\ker c/\Fbar\omega,\qquad\text{with basis the images of }e_{12},\,e_{13},\,e_{24},\,e_{34},
\]
it pairs $e_{12}$ with $e_{34}$ and $e_{13}$ with $e_{24}$. Identifying $W'$ with $W$ through $e_{12},e_{13},e_{24},e_{34}\mapsto e_1,e_2,e_3,e_4$, the action of $\Sp(W)$ on $W'$ is a homomorphism of algebraic groups
\[
E\colon\Sp_4\longrightarrow\Sp_4 .
\]
On the diagonal torus, $E(\mathrm{diag}(x,y,y^{-1},x^{-1}))=\mathrm{diag}(xy,xy^{-1},x^{-1}y,x^{-1}y^{-1})$. Let $x_\alpha(t)=1+t(E_{12}+E_{34})$ and $x_\beta(t)=1+tE_{23}$ be the root subgroups of the short and the long simple root, and $x_{-\alpha}$, $x_{-\beta}$ their transposes. A direct computation in $\wedge^2W$ gives
\begin{equation}\label{eq:Eroots}
E(x_\beta(t))=x_\alpha(t),\quad E(x_\alpha(t))=x_\beta(t^2),\quad E(x_{-\beta}(t))=x_{-\alpha}(t),\quad E(x_{-\alpha}(t))=x_{-\beta}(t^2);
\end{equation}
for instance $x_\alpha(t)$ sends $e_{24}$ to $e_{24}+t\omega+t^2e_{13}$. These four subgroups generate $\Sp_4(\Fbar)$, so $E^2=F$. For odd $n=2m+1$ and $q=2^n$, \eqref{eq:Eroots} shows that $E^n=E\circ F^m$ is, on $\Sp_4(\F_q)$, the endomorphism of Tits \cite[\S1]{Tits} sending $x_\beta(t)$ to $x_\alpha(t^{2^m})$ and $x_\alpha(t)$ to $x_\beta(t^{2^{m+1}})$, and the Suzuki group is its group of fixed points:
\[
\Sz(2^n)=\{g\in\Sp_4(\Fbar):E^n(g)=g\}\subset\Sp_4(\F_q).
\]
If $f\mid n$, then $\Sz(2^n)\cap\Sp_4(\F_{2^f})=\Sz(2^f)$, since an element fixed by $E^n$ and by $E^{2f}=F^f$ is fixed by $E^{\gcd(n,2f)}=E^f$.

For $g\in\Sp_4(\Fbar)$ write its characteristic polynomial as $X^4+aX^3+bX^2+aX+1$. If $g=\mathrm{diag}(x,y,y^{-1},x^{-1})$, then $a=x+x^{-1}+y+y^{-1}$ and $b=(x+x^{-1})(y+y^{-1})$, and the same expressions for $E(g)$ are $(x+x^{-1})(y+y^{-1})=b$ and $x^2+x^{-2}+y^2+y^{-2}=a^2$. As $E$ preserves Jordan decompositions and every semisimple element is conjugate into the torus, $E$ acts on characteristic polynomials by \eqref{eq:E} for every $g\in\Sp_4(\Fbar)$.

\subsection{Periods and descent}\label{ssec:descent}
Let $\Gamma$ be a group and $\rhobar\colon\Gamma\to\Sp_4(\Fbar)$ an absolutely irreducible representation with finite image. We call $n\ge1$ an \emph{$E$-period} of $\rhobar$ if $E^n\circ\rhobar$ and $\rhobar$ are isomorphic as representations on $\Fbar^4$. If $\rhobar$ takes values in $\Sp_4(\F_{2^k})$, then $2k$ is an $E$-period. By Schur's lemma an isomorphism between two absolutely irreducible representations into $\Sp_4(\Fbar)$ can be scaled into $\Sp_4(\Fbar)$, and $E$ applied to it is again an isomorphism; so the $E$-periods are the positive multiples of the least one.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:symplectic}
Let $\rhobar\colon\Gamma\to\GL_4(\Fbar)$ be absolutely irreducible with finite image, and suppose that every $\rhobar(\gamma)$ has a characteristic polynomial of the form $X^4+aX^3+bX^2+aX+1$. Then $\rhobar$ is conjugate to a representation with values in $\Sp_4(\Fbar)$.
\end{lemma}

\begin{proof}
The characteristic polynomial of $\rhobar(\gamma^{-1})$ is the reciprocal of that of $\rhobar(\gamma)$, hence equal to it, so $\rhobar$ and its dual have the same characteristic polynomials and are isomorphic by the Brauer--Nesbitt theorem. By Fong's lemma \cite[Lemma~7]{GowMurray}, a nontrivial self-dual irreducible module of a finite group in characteristic~$2$, here $\Fbar^4$ for $\rhobar(\Gamma)$, carries a nondegenerate invariant alternating form; we recall the short proof. A nonzero invariant bilinear form $B$ is unique up to a scalar, and as its transpose is also invariant, $B$ is symmetric. The map $v\mapsto B(v,v)$ is additive and satisfies $B(tv,tv)=t^2B(v,v)$, so its kernel is a $\Gamma$-stable subspace of codimension at most one, hence everything. So $B$ is alternating, and it is nondegenerate because its kernel is $\Gamma$-stable.
\end{proof}

The following is the Lang--Steinberg theorem for $E^n$, with its short proof.

\begin{lemma}\label{lem:lang}
Let $n$ be odd and $\Phi=E^n$.
\begin{enumerate}
\item The map $g\mapsto g^{-1}\Phi(g)$ from $\Sp_4(\Fbar)$ to itself is surjective.
\item If $\rhobar\colon\Gamma\to\Sp_4(\Fbar)$ is absolutely irreducible and $n$ is an $E$-period of $\rhobar$, then $\rhobar$ is conjugate under $\Sp_4(\Fbar)$ to a representation with values in $\Sz(2^n)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $G=\Sp_4$ act on itself by $g\cdot x=gx\Phi(g)^{-1}$. The stabilizer of $x$ is the group of fixed points of $\Phi_x=\mathrm{Int}(x)\circ\Phi$, which lies in that of $\Phi_x^2=\mathrm{Int}(x\Phi(x))\circ F^n$. For $\psi=\mathrm{Int}(y)\circ F^n$ the fixed points are the fiber over~$1$ of $g\mapsto g^{-1}\psi(g)$, whose differential at~$1$ is $-1$ since $d\psi=0$; so they form a closed subgroup with zero tangent space, which is finite. Every orbit therefore has dimension $\dim G$ and is open in the irreducible variety $G$, so there is one orbit, and $x=g\Phi(g)^{-1}$ for some $g$; replacing $g$ by $g^{-1}$ gives (a).

(b) Let $A\in\GL_4(\Fbar)$ with $A\rhobar(\gamma)A^{-1}=\Phi(\rhobar(\gamma))$ for all $\gamma$. The form $(v,w)\mapsto\langle Av,Aw\rangle$ is invariant under $\rhobar$, so by Schur's lemma it is a multiple of $\langle\,,\rangle$, and after scaling $A\in\Sp_4(\Fbar)$. By (a), applied to $A^{-1}$, there is $g\in\Sp_4(\Fbar)$ with $A=\Phi(g)^{-1}g$, and then $\Phi(g\rhobar g^{-1})=g\rhobar g^{-1}$.
\end{proof}

\begin{lemma}\label{lem:traces}
Let $\Gamma$ be a finite group and $V_1,\dots,V_m$ pairwise non-isomorphic simple $\Fbar[\Gamma]$-modules. Then the functions $\tr_{V_1},\dots,\tr_{V_m}$ on $\Gamma$ are linearly independent over $\Fbar$.
\end{lemma}

\begin{proof}
The semisimple quotient of $\Fbar[\Gamma]$ is the product of the algebras $\mathrm{End}(V)$ over the simple modules $V$. Lift to $\Fbar[\Gamma]$ an element that is a matrix unit $E_{11}$ in $\mathrm{End}(V_j)$ and zero in the other factors; its trace is $1$ on $V_j$ and $0$ on $V_i$ for $i\ne j$. Extending a relation $\sum_ic_i\tr_{V_i}=0$ linearly to $\Fbar[\Gamma]$ and evaluating at this element gives $c_j=0$.
\end{proof}

\subsection{The image}\label{ssec:image}
For odd $n$ put $q=2^n$ and $r_n=2^{(n+1)/2}$, so that $(q+r_n+1)(q-r_n+1)=q^2+1$. For $n>1$, Suzuki's classification of the subgroups of $\Sz(q)$, as Downs and Jones state it \cite[Prop.~3.4, \S\S2.2--2.3]{DownsJones}, puts every proper subgroup in a conjugate of one of the following: the subfield subgroups $\Sz(2^f)$ with $f\mid n$, $f<n$; the stabilizer of a point of the ovoid, of order $q^2(q-1)$; the normalizer of a torus of order $q-1$, dihedral of order $2(q-1)$; and the normalizers $A\rtimes\langle c\rangle$ of cyclic tori $A$ of orders $q\pm r_n+1$, with $c$ of order $4$ acting on $A$ by $a\mapsto a^q$. The group $\Sz(2)$ is isomorphic to $\mathrm{AGL}_1(5)=A\rtimes\langle c\rangle$, with $|A|=5=q+r_1+1$ and $c$ acting by $a\mapsto a^2$ \cite[\S2.2]{DownsJones}.

\begin{proposition}\label{prop:image}
Let $\ell$ be an odd prime, $n\ge1$ odd, $q=2^n$, and $\rhobar\colon G_\Q\to\Sz(q)$ absolutely irreducible with least $E$-period $n$. Suppose that $\rhobar$ is unramified at every odd prime other than $\ell$, and that $\rhobar(I_\ell)$ is cyclic of odd order $d$, prime to $\ell$, with $d\nmid q-1$ and $\ell\not\equiv\pm1\pmod d$. Suppose moreover that one of the following holds:
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item\label{im:quartic} $\ell\equiv\pm1\pmod8$;
\item\label{im:trace} $\ell\ne3$ and $\tr\rhobar(\Frob_3)\ne0$.
\end{enumerate}
Then $n>1$ and $\rhobar(G_\Q)=\Sz(2^n)$.
\end{proposition}

\begin{proof}
Let $H=\rhobar(G_\Q)$, and suppose that $n=1$ or that $H\ne\Sz(q)$. If $H$ lies in a conjugate of $\Sz(2^f)$ with $f<n$, then $f$ is an $E$-period, against the minimality of $n$. The group $H$ contains $\rhobar(I_\ell)$, of odd order $d\nmid q-1$, while the odd part of $q^2(q-1)$ and of $2(q-1)$ is $q-1$; so $H$ lies neither in the stabilizer of a point nor in the normalizer of the torus of order $q-1$. So $H\subset N_A=A\rtimes\langle c\rangle$ as above, where $|A|$ is odd and divides $q^2+1$, and $c^2$ acts on $A$ by $a\mapsto a^{q^2}=a^{-1}$; for $n=1$, $N_A=\Sz(2)$.

The elements of $N_A$ outside $A$ have order dividing $4$: for $j$ odd, $(ac^j)^4=a^{(1+q^j)(1+q^{2j})}=1$, and $(ac^2)^2=1$.

Under either condition, note first that $\rhobar(I_\ell)\subset A$, as its order is odd. If $H\subset A\langle c^2\rangle$, then $H$ has an abelian subgroup $H\cap A$ of index at most two, of odd order: for an eigenvector $v$ of $H\cap A$ and $h\in H\smallsetminus A$, the span of $v$ and $hv$ is stable under $H$, against irreducibility. So $G_\Q\to H\to N_A/A\cong\Z/4$ is surjective. It is unramified at every odd prime, $\ell$ included, and cuts out a cyclic quartic field $K$, unramified outside $2$.

Under \ref{im:trace}, $K$ lies in a cyclotomic field $\Q(\zeta_{2^m})$ by the Kronecker--Weber theorem, and $(\Z/2^m\Z)^\times=\{\pm1\}\times\langle5\rangle$. A surjection $\chi$ from this group onto $\Z/4\Z$ sends $5$ to a generator, and $3=-5^k$ with $k$ odd, as $-3\equiv5\pmod8$; so $\chi(3)=\chi(-1)+k\chi(5)$ is a generator, and $\rhobar(\Frob_3)\in Ac^j$ with $j$ odd. By the second paragraph $\rhobar(\Frob_3)^4=1$, so $(\rhobar(\Frob_3)-1)^4=0$ in characteristic~$2$, its characteristic polynomial is $(X+1)^4=X^4+1$ and its trace is~$0$, against \ref{im:trace}.

Under \ref{im:quartic}, complex conjugation maps into the subgroup of order two, which fixes the quadratic subfield of $K$; that subfield is real and unramified outside $2$, so it is $\Q(\sqrt2)$. Let $\varphi$ be an arithmetic Frobenius element at $\ell$. Since $\rhobar(I_\ell)$ has order prime to $\ell$, it is a quotient of tame inertia, and $\rhobar(\varphi)x\rhobar(\varphi)^{-1}=x^\ell$ for $x\in\rhobar(I_\ell)$. If $\rhobar(\varphi)\in Ac^j$, conjugation by it acts on $A$ by $a\mapsto a^{q^j}$, which is $a\mapsto a^{\pm1}$ for even $j$; as $\ell\not\equiv\pm1\pmod d$, $j$ is odd. So $\ell$ is inert in $K$, hence in $\Q(\sqrt2)$, against $\ell\equiv\pm1\pmod8$.
\end{proof}

\section{Forms on definite orthogonal groups}\label{sec:forms}

The one step of this section that needs more than a citation is that every eigenform of $M_\theta$ has a cuspidal parameter on $\GL_4$ (\cref{prop:general}); it rests on the representation at $\ell$ and on a congruence with forms of a regular weight.

\subsection{Lattices and types}\label{ssec:types}
Let $\ell$ be an odd prime, $L$ and $G=\SO(V)$, $V=L\otimes\Q$, as in the introduction. Over $\Z_\ell$, $L=U\perp\langle\ell\varepsilon\rangle$ with $U$ unimodular of rank~$4$ and $\varepsilon\in\Z_\ell^\times$. At $p\nmid2\ell$ the lattice is unimodular, and over $\Z_2$ it is the sum of an even unimodular lattice of rank~$4$ and a line of norm $2a$, $a\in\Z_2^\times$, with $-2a$ represented by each even unimodular plane over $\Z_2$; so $G$ is split at every prime $p\ne\ell$, and $K_p=\SO(L\otimes\Z_p)$ is hyperspecial there. As $G(\R)$ is compact, $G$ is not split at $\ell$, and $U/\ell U$ is a quadratic space of minus type. The group $K_\ell$ acts on $L/\ell L$ and on its nondegenerate quotient $U/\ell U$, and the resulting map $K_\ell\to\Orth(U/\ell U)=\Orth_4^-(\F_\ell)$ is surjective, with pro-$\ell$ kernel $K_\ell^1$.

Let $T\subset\SO_4^-(\F_\ell)$ be the torus of order $\ell^2+1$. Its rational Weyl group in $\SO_4^-(\F_\ell)$ has order two and acts by $t\mapsto t^{\ell^2}=t^{-1}$, and $\Orth_4^-(\F_\ell)$ adds $t\mapsto t^\ell$. If $\theta^2\ne1$, the characters $\theta,\theta^\ell,\theta^{-1},\theta^{-\ell}$ are distinct, as $\gcd(\ell\pm1,\ell^2+1)=2$. Then $R_\theta=-R_T^\theta$ is an irreducible character of $\SO_4^-(\F_\ell)$ \cite[Prop.~7.4]{DeligneLusztig}, cuspidal as $T$ lies in no proper rational parabolic subgroup \cite[Thm.~8.3]{DeligneLusztig}, of degree $\ell^2-1$ \cite[Prop.~2.5]{Geck}; $R_{\theta^\ell}\ne R_\theta$, and $\tau_\theta=\Ind R_\theta$ is irreducible of degree $2(\ell^2-1)$, with $\tau_\theta\cong\tau_{\theta^\ell}\cong\tau_\theta^\vee$. Put
\[
X_\ell=G(\Q)\backslash G(\A_f)\big/K_\ell^1\textstyle\prod_{p\ne\ell}K_p,
\]
a finite set with a right action of $\Orth_4^-(\F_\ell)$. Then $M_\theta\cong\mathrm{Hom}_{\Orth_4^-(\F_\ell)}(\tau_\theta,\Qbar[X_\ell])$.

\subsection{Hecke operators}\label{ssec:hecke}
For $p\nmid2\ell$, $T_1(p)$ and $T_2(p)$ are the operators of the double cosets $K_p\mu(p)K_p$ for the cocharacters $\mu=e_1$ and $e_1+e_2$ of a split maximal torus; on lattices they sum over the $p$-neighbors along the isotropic lines and planes of $L/pL$, and their degrees are $p^3+p^2+p+1$ and $p(p^3+p^2+p+1)$. They commute with the action of $\Orth_4^-(\F_\ell)$ and are self-adjoint for $\langle f,f'\rangle=\sum_x|\Gamma_x|^{-1}\langle f(x),f'(x)\rangle$, $\Gamma_x$ the finite stabilizers, so $M_\theta$ has a basis of eigenforms. The dual group of $G$ is $\Sp_4(\mathbb C)$; $e_1$ is the minuscule weight of its standard representation, and $e_1+e_2$ is the highest weight of its representation $\wedge^2_0$ of dimension $5$, whose only lower dominant weight is $0$, of multiplicity one. So by Gross's formula as stated by Chenevier and Lannes \cite[Ch.~VI, Prop.~2.6(i),(ii)]{ChenevierLannes}, on an unramified representation with Satake parameter $s_p\in\Sp_4(\mathbb C)$,
\begin{equation}\label{eq:satake5}
T_1(p)=p^{3/2}\tr s_p,\qquad T_2(p)=p^2\tr\wedge^2_0s_p-1.
\end{equation}
With the semisimple part of $\rho(\Frob_p)$ conjugate to $p^{3/2}s_p$, the coefficients of $X^2$ in \eqref{eq:Hp} are $p^3(\tr\wedge^2_0s_p+1)=pT_2(p)+p^3+p$, which is \eqref{eq:Hp}.

The neighbor operators preserve the functions with values in a lattice. Let $\mathcal K\subset\overline{\Q}_2$ be a finite extension of $\Q_2$ over which $\tau_\theta$ is defined and whose residue field contains the values of every mod~$2$ eigensystem $\lambda$ with $h_\theta(\lambda)\ne0$, $\mathcal O$ its ring of integers and $\Bbbk$ its residue field, and write $M_\theta\otimes\mathcal K$ for $\mathrm{Hom}_{\Orth_4^-(\F_\ell)}(\tau_{\theta,\mathcal K},\mathcal K[X_\ell])$, with $\tau_{\theta,\mathcal K}$ a model of $\tau_\theta$ over $\mathcal K$. For any Hecke-stable $\mathcal O$-lattice $M^\circ$ in $M_\theta\otimes\mathcal K$, the Hecke algebra it generates is finite over $\mathcal O$ and $M^\circ$ is the sum of its localizations, one for each such $\lambda$; so $h_\theta(\lambda)$ is the rank of the localization of $M^\circ$ at the eigensystem~$\lambda$, that is, the dimension of the generalized eigenspace of $\lambda$ in $M^\circ\otimes_{\mathcal O}\Fbar$.

\subsection{The representation at \texorpdfstring{$\ell$}{l}}\label{ssec:local5}
We identify $T$ with the group of elements of $\F_{\ell^4}^\times$ of norm one to $\F_{\ell^2}^\times$ by one of its eigencharacters on $\overline L\otimes\overline\F_\ell$, and write $\tilde\theta$ for the character $z\mapsto\theta(z^{\ell^2-1})$ of $\F_{\ell^4}^\times$, viewed as a character of the tame inertia group of $\Q_\ell$.

\begin{lemma}\label{lem:local5}
Let $\theta^2\ne1$ and let $\pi_\ell$ be an irreducible representation of $G(\Q_\ell)$ containing $\tau_\theta$. Then $\pi_\ell=\mathrm{c}\text{-}\mathrm{Ind}_{K_\ell}^{G(\Q_\ell)}\tau_\theta$, $\mathrm{Hom}_{K_\ell}(\tau_\theta,\pi_\ell)$ is a line, and the $L$-packet of $\pi_\ell$ is $\{\pi_\ell\}$, with parameter $\varphi_\theta$: irreducible, symplectic, tame, of dimension~$4$, with inertia acting by $\tilde\theta,\tilde\theta^\ell,\tilde\theta^{\ell^2},\tilde\theta^{\ell^3}$.
\end{lemma}

\begin{proof}
The restriction of $\tau_\theta$ to the parahoric subgroup is the sum of the cuspidal $R_\theta$ and $R_{\theta^\ell}$, and $K_\ell$ is its normalizer, so the compact induction is irreducible and supercuspidal \cite[Prop.~6.6]{MoyPrasad}, and $\pi_\ell$ equals it by Frobenius reciprocity. We compute its parameter with Lust and Stevens. We fix an identification of $\overline\F_\ell^\times$ with the roots of unity of order prime to~$\ell$ in $\C^\times$; it defines the duality of finite tori, for $\SO_4^-$ and $\GL_4$ alike, and the polynomials attached to the cuspidal representations of $\GL_4(\F_\ell)$ \cite[\S3]{LustStevens}. On the standard representation of the dual group, the dual torus of $T$ lies in a maximal torus of $\GL_4$ dual to $\F_{\ell^4}^\times$, and the inclusion is dual to the map $\F_{\ell^4}^\times\to T$, $z\mapsto z^{1-\ell^2}$, through which $\theta$ pulls back to $\tilde\theta^{-1}=\tilde\theta^{\ell^2}$. So $R_\theta$ lies in the Lusztig series of a semisimple element whose characteristic polynomial $Q$ is that of the cuspidal representation of $\GL_4(\F_\ell)$ attached to $\tilde\theta$, irreducible of degree~$4$. Let $\varsigma,\varsigma'$ be the two self-dual depth-zero cuspidal representations of $\GL_4(\Q_\ell)$ attached to $Q$. The parameters $f_1,f_2$ of \cite[(5.1)]{LustStevens} are the exponents in the quadratic relations $(T_i-\ell^{f_i})(T_i+1)=0$ of the Hecke algebra of the cover of $\varsigma\otimes\pi_\ell$ \cite[\S5]{LustStevens}, and the table of \cite[\S7.6]{LustStevens} gives $f=(2m_Q+1)\cdot4/2$ on each factor, where $Q$ occurs with exponent $(m_Q^2+m_Q)/2$ in the characteristic polynomial of the semisimple element attached to the cuspidal representation of that factor: $m_Q=1$ on the factor $\SO_4^-$ and $m_Q=0$ on the trivial factor. So $f_1=6$ and $f_2=2$, the two reducibility points are $(6\pm2)/8$, and $\{s_\pi(\varsigma),s_\pi(\varsigma')\}=\{1,\tfrac12\}$. Both are positive, so the inductions of $\varsigma\otimes\pi_\ell$ and $\varsigma'\otimes\pi_\ell$ to the inner form of rank larger by four are irreducible \cite[Thm.~4.1(ii)]{LustStevens}. By Adrian and Roe \cite[Prop.~3.4]{AdrianRoe} the parameter of $\varsigma$ is induced from the unramified quartic extension by a character restricting to $\tilde\theta$ on the units, and $\varsigma'$ is its twist by an unramified character of order~$8$; one of the two parameters is symplectic, the one induced from a character with value $-1$ at $\ell$, as in \cite[Prop.~3.1]{KLS1}, which assumes inertia of prime order (for $\tilde\theta$ the same construction is symplectic by the proof of \cref{lem:lift}(b)), say that of $\varsigma_s$, and we call it $\varphi_\theta$. Let $\varphi$ be the parameter of $\pi_\ell$, which is bounded \cite[Thm.~3.14(1), and Thm.~3.11(5)]{Ishimoto}. It is discrete: otherwise its packet would consist of constituents of tempered representations induced from proper parabolic subgroups \cite[\S4.6]{Ishimoto}, none of them square-integrable \cite[(6.2)]{Ishimoto}, while $\pi_\ell$ is supercuspidal. If $\varphi_\theta$ were not a summand of $\varphi$, then the centralizer of $\varphi'=\varphi\oplus2\varphi_\theta$ would be that of $\varphi$ times the group $\Orth(2,\C)$ acting on the multiplicity space of $\varphi_\theta$. The central element $-1$ acts there by $-I_2$, of determinant~$1$, so the component group of $\varphi'$ is that of $\varphi$ times $\Z/2\Z$, with the center in the component group of $\varphi$, and each character of the component group of $\varphi$ has two extensions with the same restriction to the center. The inner form of rank larger by four has the anisotropic kernel of $G(\Q_\ell)$, so, like $G(\Q_\ell)$, it is not quasi-split and prescribes the same nontrivial character of the center \cite[\S2.2]{Ishimoto}; so its packet for $\varphi'$ would be twice as large as that of $\varphi$ \cite[Thm.~3.11(4)]{Ishimoto}; but it consists of the constituents of the inductions of $\varsigma_s\otimes\pi$, $\pi\in\Pi_\varphi$ \cite[\S4.6]{Ishimoto}, each with at most two constituents, so all of these inductions would be reducible, $\pi_\ell$ included. So $\varphi=\varphi_\theta$, its component group is $\{\pm1\}$, and the packet is $\{\pi_\ell\}$. Finally, by Frobenius reciprocity, $\mathrm{Hom}_{K_\ell}(\tau_\theta,\pi_\ell)=\mathrm{End}_{G(\Q_\ell)}(\pi_\ell)$, a line as $\pi_\ell$ is irreducible.
\end{proof}

\subsection{Parameters and Galois representations}\label{ssec:galois}
Ishimoto's classification \cite[Thms.~3.12--3.14]{Ishimoto} attaches to each eigenform $\pi$ of $M_\theta$ a global parameter $\psi$, a formal sum of cuspidal self-dual representations of general linear groups with Arthur $\mathrm{SL}_2$'s, matching $\pi$ at almost all places; for generic $\psi$ it describes the local packets and the multiplicities. As $G(\R)$ is compact, $\pi_\infty$ and $\psi_\infty$ have the same infinitesimal character: in the stabilized trace formula \cite[\S5.1 and Prop.~5.1]{Ishimoto}, the transfer at the real place is compatible with the action of the center of the enveloping algebra, which separates the infinitesimal characters, as in Taïbi's proof of his Theorem~4.0.1 \cite[proof of Thm.~4.0.1]{Taibi}.

\begin{proposition}\label{prop:general}
Let $\theta^2\ne1$.
\begin{enumerate}
\item\label{gen:a} The parameter of every eigenform of $M_\theta$ is a cuspidal symplectic representation $\mu$ of $\GL_4(\A_\Q)$ with $\mu_\ell\leftrightarrow\varphi_\theta$, unramified at every prime other than $\ell$, with infinitesimal character $(\tfrac32,\tfrac12,-\tfrac12,-\tfrac32)$ at $\infty$.
\item\label{gen:b} Conversely every such $\mu$ is the parameter of exactly one eigensystem of $M_\theta$, and that eigensystem has multiplicity one.
\item\label{gen:c} For such $\mu$ there is a continuous semisimple $\rho\colon G_\Q\to\GL_4(\overline{\Q}_2)$, unramified outside $2\ell$, with characteristic polynomial \eqref{eq:Hp} at every $p\nmid2\ell$ and $\rho|_{W_{\Q_\ell}}\cong\varphi_\theta\otimes|\cdot|^{-3/2}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Regular weight.} Let $V_\xi$ be the irreducible representation of $G$ of highest weight $\xi=(2,1)$, so that $\xi+\delta=(\tfrac72,\tfrac32)$ with $\delta$ the half-sum of the positive roots, and let $\pi'$ be an automorphic representation of $G$ with $\pi'_\infty=V_\xi$ and $\pi'_\ell\supset\tau_\theta$. Its parameter $\psi'$ has infinitesimal character $\{\pm\tfrac72,\pm\tfrac32\}$ at $\infty$, in which no two entries differ by~$1$, so no block of $\psi'$ has a nontrivial Arthur $\mathrm{SL}_2$, and $\psi'$ is generic. Then $\pi'_v\in\Pi_{\psi'_v}$ at every place \cite[Thm.~3.14]{Ishimoto}. At $\ell$, an unbounded $\psi'_\ell$ has a packet of representations induced from proper parabolic subgroups, so $\psi'_\ell$ is bounded, and $\psi'_\ell=\varphi_\theta$ by \cref{lem:local5} and the disjointness of packets. As $\varphi_\theta$ is irreducible of dimension~$4$, $\psi'$ is a single cuspidal symplectic $\mu'$, regular algebraic and polarized, and Barnet-Lamb, Gee, Geraghty and Taylor \cite[Thm.~2.1.1]{BLGGT} give, for $p_0=2$, a semisimple $r_{\pi'}\colon G_\Q\to\GL_4(\overline{\Q}_{p_0})$ with $\mathrm{WD}(r_{\pi'}|_{G_{\Q_v}})^{F\text{-ss}}\cong\mathrm{rec}(\mu'_v\otimes|\cdot|^{-3/2})$ for $v\ne p_0$: its characteristic polynomial at $p\nmid p_0\ell$ where $\pi'$ is unramified is \eqref{eq:Hp} for the eigenvalues of $\pi'$, and its restriction to $W_{\Q_\ell}$ is $\varphi_\theta\otimes|\cdot|^{-3/2}$.

\emph{A congruence.} Let $\pi$ be an eigenform of $M_\theta$. Let $\mathcal K'$ be a finite extension of $\Q_{p_0}$ over which $\tau_\theta$ is defined, containing the eigenvalues, with integers $\mathcal O$ and uniformizer $\varpi$, and fix stable lattices $\tau^\circ\subset\tau_\theta$ and $V^\circ\subset V_\xi$, the latter for $G(\Z_{p_0})$. For $m\ge1$ let $U_m\subset G(\Z_{p_0})$ be open, torsion free and pro-$p_0$, acting trivially on $V^\circ/\varpi^m$. The global stabilizers at level $U_m$ are finite and torsion free, hence trivial, so the module $S_m$ of forms of weight $V^\circ$ and type $\tau^\circ$ at level $U_m$ commutes with reduction modulo $\varpi^m$. The polynomial algebra $\mathbf T$ over $\mathcal O$ in the $T_1(p),T_2(p)$, $p\nmid p_0\ell$, acts on $S_m$ through a finite reduced $\mathcal O$-algebra $\mathbf T_m$, which embeds in a product of copies of $\overline{\Q}_{p_0}$ over the eigensystems $\pi'$ of $S_m\otimes\mathcal K'$; these are as in the previous paragraph. If $f$ is a primitive integral eigenform for $\pi$ of trivial weight, that is, one with a value outside $\varpi\tau^\circ$, and $v\in V^\circ$ is a basis vector, $f\otimes v$ is an eigenvector of $S_m/\varpi^m$ generating a free $\mathcal O/\varpi^m$-module, so the eigensystem of $\pi$ modulo $\varpi^m$ factors through $\chi_m\colon\mathbf T_m\to\mathcal O/\varpi^m$. The function $t=(\tr r_{\pi'})_{\pi'}$ on $G_\Q$ is continuous with $t(\Frob_p)=T_1(p)\in\mathbf T_m$, so by Chebotarev's theorem it takes values in the closed subring $\mathbf T_m$. For $p\nmid p_0\ell$ and $1\le j\le4$, $t(\Frob_p^j)$ is the $j$-th power sum of the roots of \eqref{eq:Hp}, a polynomial over $\Z$ in $T_1(p)$ and $T_2(p)$. Each component of $t$ satisfies the identities of the trace of a representation of dimension~$4$, so $t_m=\chi_m\circ t$ is a continuous function with values in $\mathcal O/\varpi^m$ satisfying them. On $W_{\Q_\ell}$ every component of $t$ is $\tr(\varphi_\theta\otimes|\cdot|^{-3/2})$. The $t_m$ are compatible, and their limit $t_\infty$ is a continuous function with values in $\mathcal O$ satisfying the same identities, so a pseudocharacter of dimension~$4$ over $\overline{\Q}_{p_0}$. By the theorem of Procesi and Taylor, in the form of \cite[Prop.~1.29 and Thm.~2.12]{ChenevierPseudo}, applied in characteristic zero, it is the trace of a semisimple representation $\rho_{\pi,p_0}$ of $G_\Q$ over $\overline{\Q}_{p_0}$. At $p\nmid p_0\ell$ the power sums $t_\infty(\Frob_p^j)$, $j\le4$, are those of the roots of \eqref{eq:Hp} for the eigenvalues of $\pi$, so by Newton's identities $\rho_{\pi,p_0}(\Frob_p)$ has characteristic polynomial \eqref{eq:Hp}, and its trace on $W_{\Q_\ell}$ is that of the irreducible $\varphi_\theta\otimes|\cdot|^{-3/2}$; so $\rho_{\pi,p_0}$ is irreducible.

\emph{General type.} Let $\psi$ be the parameter of $\pi$; its infinitesimal character at $\infty$ is $\{\pm\tfrac32,\pm\tfrac12\}$, regular. If $\psi$ is not a cuspidal representation of $\GL_4$, it is, with $\chi$ a quadratic character and $\mu_2,\mu_2'$ cuspidal representations of $\GL_2$ attached to modular forms, one of: $\chi[4]$; $\chi[2]\boxplus\mu_2$ with $\mu_2$ of weight~$4$; $\mu_2[2]$ with $\mu_2$ orthogonal, of weight~$3$; $\mu_2\boxplus\mu_2'$ with weights $4$ and~$2$. A sum $\mu\boxplus\mu^\vee$ with $\mu$ not self-dual and repeated blocks are excluded by the regularity. In each case there is a reducible semisimple $\rho_\psi$ with characteristic polynomial \eqref{eq:Hp} at almost every $p$, built from the Galois representations of these modular forms with Tate twists; for $\mu_2[2]$ one uses the regular algebraic $\mu_2|\det|^{-1/2}$. The traces of $\rho_\psi$ and $\rho_{\pi,p_0}$ are continuous and agree at almost all Frobenius elements, hence everywhere, so $\rho_\psi\cong\rho_{\pi,p_0}$ by the Brauer--Nesbitt theorem, which is absurd as $\rho_{\pi,p_0}$ is irreducible. So $\psi=\mu$ is cuspidal and generic, $\pi_v\in\Pi_{\mu_v}$ at every place \cite[Thm.~3.14]{Ishimoto}, $\mu_\ell\leftrightarrow\varphi_\theta$ by \cref{lem:local5}, and $\mu_p$ is unramified for $p\ne\ell$. This proves \ref{gen:a}.

\emph{Multiplicity.} For such $\mu$ the component group is $\{\pm1\}$ and $\epsilon_\mu=1$, so the multiplicity formula \cite[Thm.~3.13, via Thm.~3.14(2)]{Ishimoto} asks only that the central characters of the local inner-form data multiply to one, which holds. The local packets have a single member with the required invariants: $\{\pi_\ell\}$ at $\ell$ by \cref{lem:local5}, the trivial representation at $\infty$, as $\mu_\infty$ is tempered by Clozel's purity lemma \cite[Lemma~4.9]{Clozel} and so, its infinitesimal character being regular, is the discrete series parameter, whose packet on the compact form is the trivial representation; and the unramified member at $p\ne\ell$. So $\mu$ comes from exactly one automorphic representation, of multiplicity one, whose $\tau_\theta$-isotypic part at $\ell$ is one copy, and no other $\mu'$ has its eigensystem: by \eqref{eq:satake5} the eigenvalues fix the characteristic polynomial of the Satake parameter at every $p\nmid2\ell$, so $\mu'_p\cong\mu_p$ there, and $\mu'=\mu$ \cite[Thm.~4.8]{JacquetShalika}. This is \ref{gen:b}. Part \ref{gen:c} is \cite[Thm.~2.1.1]{BLGGT} for $\mu$ with $p_0=2$, as in the first paragraph.
\end{proof}

\subsection{Residual representations}\label{ssec:residual}
Fix $\theta\ne1$ of odd order $d$. Then $\theta^2\ne1$, the reduction of $\tilde\theta$ modulo the maximal ideal has order $d$, reduction being injective on roots of unity of odd order, and we write $\bar\theta$ for it.

\begin{lemma}\label{lem:residual}
Let $\lambda$ be a mod~$2$ eigensystem with $h_\theta(\lambda)\ne0$.
\begin{enumerate}
\item The semisimple $\rhobar_\lambda$ is absolutely irreducible, already on the decomposition group at $\ell$, and conjugate into $\Sp_4(\Fbar)$; it is unramified outside $2\ell$, and $\rhobar_\lambda(I_\ell)$ is cyclic of order $d$, acting by $\bar\theta,\bar\theta^\ell,\bar\theta^{-1},\bar\theta^{-\ell}$.
\item For every $j\ge0$, $E^j\circ\rhobar_\lambda$ is absolutely irreducible, with inertia at $\ell$ acting by the four distinct characters $\bar\theta^{(1+\ell)^j\ell^i}$, $0\le i\le3$, and its characteristic polynomials at the $\Frob_p$, $p\nmid2\ell$, are given by $E^j\lambda$ through \eqref{eq:E}; for $j=1$ the characters are $\bar\vartheta^{\pm1},\bar\vartheta^{\pm\ell}$, $\vartheta=\theta^{1+\ell}$, and the characteristic polynomial is $X^4+b_pX^3+a_p^2X^2+b_pX+1$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \cref{prop:general}, $\rho|_{I_\ell}$ is the sum of the four characters $\tilde\theta^{\ell^j}$ of order $d$, so after reduction inertia acts through a cyclic group of order $d$, semisimply, by the four distinct characters $\bar\theta^{\ell^j}$. A Frobenius element at $\ell$ carries the $\bar\theta^{\ell^j}$-eigenline to the $\bar\theta^{\ell^{j\pm1}}$-eigenline, so it permutes the four lines cyclically, and a subspace stable under the decomposition group is $0$ or everything. As \eqref{eq:Hp} reduces to $X^4+a_pX^3+b_pX^2+a_pX+1$, \cref{lem:symplectic} conjugates $\rhobar_\lambda$ into $\Sp_4(\Fbar)$. On a generator of $\rhobar_\lambda(I_\ell)$ with eigenvalues $x^{\pm1},y^{\pm1}$, $x=\zeta$, $y=\zeta^\ell$, the isogeny gives $(xy)^{\pm1}=\zeta^{\pm(1+\ell)}$ and $(x/y)^{\pm1}=\zeta^{\pm(1-\ell)}=\zeta^{\mp\ell(1+\ell)}$, using $\zeta^{\ell^2}=\zeta^{-1}$; these are the characters $\bar\vartheta^{\pm1},\bar\vartheta^{\pm\ell}$, distinct as $1+\ell$ is prime to $d$, and the same argument gives (b) for $j=1$, with \eqref{eq:E} for the characteristic polynomial. Applied to $E^{j-1}\circ\rhobar_\lambda$, with $\theta^{(1+\ell)^{j-1}}$ in place of $\theta$, it gives (b) for every $j$ by induction.
\end{proof}

\section{A reflection and a parity}\label{sec:parity}

This section proves step~\ref{step:fixed}: modulo~$2$, the trace of a line neighbor operator on $M_\vartheta$ equals its trace on the forms of a matching type at~$\ell$ on a definite $\SO_6$ (\cref{prop:count}). Throughout, $\ell\ge7$ and $\vartheta\ne1$ is a character of $T$ of odd order. Let $r=1$ if $\ell\equiv3\pmod4$, and if $\ell\equiv1\pmod4$ let $r\equiv3\pmod4$ be a prime that is not a square modulo~$\ell$; among the primes of \cref{thm:sz32,thm:table}, only $\ell=17$ needs $r>1$. In both cases $r\equiv-\ell\pmod4$, and $r$ is a square modulo~$\ell$ only if $r=1$. For a lattice $\Lambda$ whose determinant is divisible by $\ell$ exactly once, $\overline\Lambda$ denotes the quotient of $\Lambda/\ell\Lambda$ by its radical, which is a line; so $\overline L=U/\ell U$.

\subsection{The lattice of rank six}\label{ssec:M}
Over $\Z_2$, $L$ is the sum of an even unimodular lattice of rank~$4$ and a line of norm $2a$ (\cref{ssec:types}). An even unimodular plane over $\Z_2$ has determinant $3$ modulo~$4$, so the summand of rank four has determinant $1$ modulo~$4$, and $a\equiv\ell\pmod4$. Hence the element of order two of the cyclic group $L^\sharp/L$ is represented by some $x_0\in L^\sharp$ with $2(x_0,x_0)\equiv a\equiv\ell\pmod4$. Let $w$ be a vector of norm $2r$ orthogonal to $L$, and
\[
M=L\oplus\Z w+\Z\,(x_0+\tfrac12w).
\]
As $2(x_0,x_0)+r\equiv0\pmod4$, $M$ is even; it is the lattice that \cite[Example~2.9]{ChenevierTaibi} attaches to $L$ and the class of $x_0$, with $d=2r$ and $m=r$. It has rank~$6$ and determinant $\ell r$, $w^\perp\cap M=L$, and $(M,w)=r\Z$, so the reflection $s_w$ in $w$ preserves $M$. Let $G'=\SO(M\otimes\Q)$ and $K'_p=\SO(M\otimes\Z_p)$. The group $G'$ is compact at~$\infty$, and the discriminant $D=-\ell r$ of $M$ is $1$ modulo~$4$. At $p\nmid\ell r$, $2$ included, $M\otimes\Z_p$ is unimodular and $K'_p$ is hyperspecial. At $\ell$, and at~$r$ if $r>1$, $M$ is the sum of a unimodular lattice of rank~$5$, which contains two hyperbolic planes, and a line; so $G'$ is quasi-split at every prime. Over $\Z_\ell$, $M=\Z_\ell w\perp U\perp\langle\ell\varepsilon\rangle$, so $\overline M=\F_\ell\bar w\perp\overline L$, and $K'_\ell$ maps onto $\Orth(\overline M)=\SO_5(\F_\ell)\times\{\pm1\}$ with pro-$\ell$ kernel $K'^1_\ell$. Put
\[
X=G'(\Q)\backslash G'(\A_f)\big/K'^1_\ell\textstyle\prod_{p\ne\ell}K'_p,\qquad\mathcal G=\SO_5(\F_\ell).
\]
As usual, $X$ is the set of pairs $(M_1,\phi)$ of a lattice $M_1$ in the genus of $M$ and an isometry $\phi\colon\overline M\to\overline M_1$, modulo $\SO(M\otimes\Q)$, and $\Orth(\overline M)$ acts on the right by $(M_1,\phi)\cdot a=(M_1,\phi a)$. The element $-1$ acts trivially, through $-I_6\in G'(\Q)$, so $\mathcal G$ acts with the orbits of $K'_\ell$. The same description holds for $X_\ell$, with $L$ and $\Orth(\overline L)=\Orth_4^-(\F_\ell)$.

Conjugation by $s_w$ preserves $G'(\Q)$, $K'^1_\ell$ and every $K'_p$, so $\sigma[g]=[s_wgs_w^{-1}]$, that is $\sigma(M_1,\phi)=(s_wM_1,s_w\phi\bar s_w)$, is an involution of $X$. Let $u=-\bar s_w\in\mathcal G$, which is $1$ on $\bar w$ and $-1$ on $\overline L$. Then $\sigma(x\cdot a)=\sigma(x)\cdot uau^{-1}$, and the centralizer of $u$ is
\[
\mathcal H=C_{\mathcal G}(u)\cong\Orth_4^-(\F_\ell),\qquad h\mapsto\det(h)\,(1\oplus h)\ \text{on}\ \F_\ell\bar w\perp\overline L,
\]
which sends $-1$ to $u$. We enlarge the level by $u$: let $z(x)=x\cdot u$, which commutes with $\sigma$, and $X''=X/\langle z\rangle$. Without enlarging the level, $z$ would act freely on the fixed points of $\sigma$ (\cref{lem:fixed}), and the trace of every operator commuting with $z$ on the quotient of \cref{ssec:tate} would vanish modulo~$2$.

\begin{lemma}\label{lem:fixed}
\begin{enumerate}
\item An isometry of determinant $1$ of a lattice $M_1$ in the genus of $M$ \textup(of $L_1$ in the genus of $L$\textup) that acts trivially on $\overline M_1$ \textup(on $\overline L_1$\textup) is the identity. So the only isometry of determinant $1$ that fixes a point $(M_1,\phi)$ of $X$ or $X_\ell$, that is, preserves $M_1$ and the marking $\phi$, is the identity.
\item The map $X_\ell\to X$ induced by the inclusion of $G$ in $G'$ as the stabilizer of $w$ is a bijection onto the set $X^\sigma$ of fixed points of $\sigma$, and it carries the action of $h\in\Orth_4^-(\F_\ell)$ to that of $\det(h)(1\oplus h)\in\mathcal H$.
\item No $x\in X$ has $\sigma x=zx$, and $z$ acts freely on $X^\sigma$. So the fixed points of $\sigma$ on $X''$ are the $z$-orbits in $X^\sigma$, which correspond to $X_\ell/\langle-1\rangle$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use that an even positive definite lattice of determinant~$2$ has rank congruent to $\pm1$ modulo~$8$ \cite[\S IV.1.10]{ChenevierLannes}.

(a) Such an isometry $\gamma$ has finite order, as the lattice is definite, and it acts trivially on the radical of $M_1/\ell M_1$ too, by the determinant. So $\gamma$ is unipotent modulo~$\ell$, $\gamma^\ell\equiv1\pmod\ell$, and $\gamma^\ell=1$ as the kernel of $\GL_6(\Z_\ell)\to\GL_6(\F_\ell)$ is torsion free. As $\GL_n(\Q)$ has no element of order $\ell$ for $n<\ell-1$, $\gamma=1$ for $L_1$, and for $M_1$ if $\ell>7$. If $\ell=7$, then $r=1$ and $M_1$ is isometric to $A_6=\{x\in\Z^7:\sum x_i=0\}$, the only even positive definite lattice of rank~$6$ and determinant~$7$ up to isometry (Conway and Sloane; see \cite[Table~1.2]{ChenevierTaibi}). Its isometries permute its roots $e_i-e_j$, so they are the maps $\pm\pi$ with $\pi$ a permutation of the coordinates, and the radical of $A_6/7A_6$ is spanned by $(1,\dots,1)$. If $\pm\pi$ acts trivially on $\overline{A_6}$, then for all $i\ne j$ the vector $\pm(e_{\pi(i)}-e_{\pi(j)})-(e_i-e_j)$, which has at most four nonzero entries, all in $\{-2,\dots,2\}$, is congruent modulo~$7$ to a multiple of $(1,\dots,1)$, hence zero; this forces the sign $+$ and $\pi=1$.

(b) The image of $(L_1,\phi)$ is $(M_1,1\oplus\phi)$, with $M_1$ glued from $L_1$ and $w$ as $M$ from $L$, and it is fixed by $\sigma$ since $s_w$ preserves $M_1$. Conversely let $x=(M_1,\phi)$ be fixed by $\sigma$. Then some improper isometry $\tau$ of $M_1$ has $\bar\tau\phi=\pm\phi\bar s_w$, and replacing $\tau$ by $-\tau$ we may take the sign $+$. By (a), $\tau$ is unique and $\tau^2=1$. Over $\Z_\ell$, $\tau$ has the eigenvalue $-1$ on the line $\phi(\F_\ell\bar w)$ of $\overline M_1$, $+1$ on its orthogonal, and $\det\tau/\det\bar\tau=1$ on the radical; so $\tau$ is the reflection in a primitive $v\in M_1$ with $\bar v\in\phi(\F_\ell\bar w)$, $\bar v\ne0$. Write $(v,M_1)=\beta\Z$. As $v/\beta$ has order $\beta$ in $M_1^\sharp/M_1$, $\beta\mid\ell r$, and $\ell\nmid\beta$ as $\bar v\ne0$. As $\tau(y)=y-2(y,v)(v,v)^{-1}v$ is integral, $(v,v)\mid2\beta$, so $(v,v)\in\{2,2r\}$. As $\phi$ is an isometry, $(v,v)\equiv2rc^2\pmod\ell$ for some $c$, so $(v,v)=2r$ when $r>1$, $r$ not being a square modulo~$\ell$. Thus $(v,v)=2r$ and $\beta=r$ in all cases, and we choose the sign of $v$ with $\bar v=\phi(\bar w)$. Then $L_1=v^\perp\cap M_1$ is even, of rank~$5$ and determinant $\ell r\cdot(v,v)/\beta^2=2\ell$, so it lies in the genus of $L$, as all such lattices do \cite[\S7.1]{ChenevierTaibi}; and as $(v,v)$ is prime to $\ell$, $\overline L_1=\bar v^\perp\subset\overline M_1$, on which $\phi$ restricts to an isometry $\phi_L\colon\overline L\to\overline L_1$. As $(v,v)/\beta=2$, the lattice $\Z v\oplus L_1$ has index~$2$ in $M_1$, so $M_1=L_1\oplus\Z v+\Z(x_1+\tfrac12v)$ with $x_1$ representing the element of order two of $L_1^\sharp/L_1$, a group of order $2\ell$: $M_1$ is glued from $L_1$ and $v$ as $M$ from $L$ and $w$. Moving $v$ to $w$ by an element of $\SO(M\otimes\Q)$, $x$ is the image of $(L_1,\phi_L)$. If two points of $X_\ell$ have the same image, an element $\gamma\in\SO(M\otimes\Q)$ carries one pair $(M_1,1\oplus\phi)$ to the other; by the uniqueness in (a) it commutes with $s_w$, so $\gamma w=\pm w$, and after multiplying $\gamma$ by $-I_6$ we may take $\gamma w=w$, as the markings send $\bar w$ to $\bar w$. Then $\gamma\in G(\Q)$ identifies the two points. Finally, an element of $K_\ell$ acting on $\overline L$ by $h$ acts on $\overline M$ by $1\oplus h$, which is $\det(h)(1\oplus h)$ up to the central $-1$.

(c) If $\sigma x=zx$, $x=(M_1,\phi)$, then, as $\bar s_wu=-1$, some improper isometry $\tau$ of $M_1$ acts trivially on $\overline M_1$, after replacing $\tau$ by $-\tau$ if needed. It acts by $-1$ on the radical, and $\tau^2=1$ by (a), so $\tau$ is the reflection in a primitive $v\in M_1$ whose image in $M_1/\ell M_1$ is radical. Over $\Z_\ell$, $M_1=U_1'\perp\Z_\ell e_1$ with $U_1'$ unimodular, and $v=\ell y+ce_1$ with $y\in U_1'$ and $c\in\Z_\ell^\times$. With $\beta$ as in (b), $\ell\mid\beta\mid\ell r$ and $\ell\mid(v,v)\mid2\beta$, so $(v,v)\in\{2\ell,2\ell r\}$. Now $(v,v)/\ell\equiv c^2(e_1,e_1)/\ell\pmod\ell$, and $(e_1,e_1)/\ell$ has the class of $\varepsilon$ modulo squares, the $\ell$-modular Jordan component being an invariant of the genus. From $\det M=\ell r$ and $M\otimes\Z_\ell=\Z_\ell w\perp U\perp\langle\ell\varepsilon\rangle$, $2\varepsilon\det U$ is a square, and $\det U$ is not, $\overline L$ being of minus type. So $(v,v)/(2\ell)$ is not a square modulo~$\ell$, which excludes $(v,v)=2\ell$, and leaves $(v,v)=2\ell r$ with $r>1$. Then $\beta=\ell r$, and $v^\perp\cap M_1$ is even, positive, of rank~$5$ and determinant $\ell r\cdot2\ell r/(\ell r)^2=2$, which is impossible.

On $X^\sigma$, $z$ is the action of $u$, which corresponds under (b) to $-1\in\Orth_4^-(\F_\ell)$. It acts freely there, as a point $x\in X^\sigma$ with $zx=x$ would have $\sigma x=zx$, against the first assertion.
\end{proof}

\subsection{Tate cohomology of a permutation module}\label{ssec:tate}
Let $\sigma$ be an involution of a finite set $S$ and $V=\Fbar[S]$. As $(1+\sigma)^2=0$, the space $\ker(1+\sigma)/\operatorname{im}(1+\sigma)$ is defined, and the classes of the fixed points of $\sigma$ form a basis of it \cite[(4.2.1)]{TV}. Let $Y$ be an endomorphism of $V$ commuting with $\sigma$. For a fixed point $x$, $Y_{\sigma y,x}=Y_{y,x}$, so
\[
Yx=\sum_{f\in S^\sigma}Y_{f,x}\,f+\sum_{\{y,\sigma y\},\ y\ne\sigma y}Y_{y,x}\,(y+\sigma y),
\]
and $Y$ induces on the quotient the operator with matrix $(Y_{f,x})_{f,x\in S^\sigma}$. Moreover $1+\sigma$ maps $V/\ker(1+\sigma)$ isomorphically onto $\operatorname{im}(1+\sigma)$, compatibly with $Y$, so by additivity of traces along $\operatorname{im}(1+\sigma)\subset\ker(1+\sigma)\subset V$,
\begin{equation}\label{eq:tate}
\tr(Y\mid V)=2\tr\bigl(Y\mid\operatorname{im}(1+\sigma)\bigr)+\tr\bigl(Y\mid\ker(1+\sigma)/\operatorname{im}(1+\sigma)\bigr)=\tr\bigl(Y\mid\ker(1+\sigma)/\operatorname{im}(1+\sigma)\bigr).
\end{equation}
We apply this to $S=X''$, with $Y$ a line neighbor operator composed with an idempotent of the group algebra of $\mathcal G$.

\subsection{Neighbors}\label{ssec:neighbors}
For $p\nmid2\ell r$ let $T'_1(p)$ be the operator on $\Qbar[X]$ that sums over the $p$-neighbors along isotropic lines, with the markings carried along. It commutes with $\sigma$, with $z$ and with $\mathcal G$, so it acts on $\Qbar[X'']$, and on $\Fbar[X'']$ as it preserves $\Z[X'']$.

\begin{lemma}\label{lem:neighbors}
For $p\nmid2\ell r$, the operator induced by $T'_1(p)$ on the quotient $\ker(1+\sigma)/\operatorname{im}(1+\sigma)$ of $\Fbar[X'']$, with basis $X_\ell/\langle-1\rangle$, is $T_1(p)$.
\end{lemma}

\begin{proof}
Let $x\in X^\sigma$ correspond to $(L_1,\phi)$, with lattice $M_1$, the reflection $\tau$ in $v$ and $L_1=v^\perp\cap M_1$ as in \cref{lem:fixed}. Over $\Z_p$, $M_1=\Z_pv\perp L_1$, as $(v,v)=2r$ and the index~$2$ of $\Z v\oplus L_1$ in $M_1$ are prime to~$p$. The reflection $\tau$ permutes the $p$-neighbors of $M_1$, and as it fixes every point of $X^\sigma$, in an entry of $T'_1(p)$ between two fixed points the neighbors not stable under $\tau$ pair off. A $\tau$-stable isotropic line of $M_1/pM_1$ lies in an eigenspace of $\tau$, and $\F_p\bar v$ is anisotropic, so it lies in $L_1/pL_1$; the neighbor of $M_1$ along it is glued from $\Z v$ and the neighbor of $L_1$ along the same line. So modulo~$2$ the entries of $T'_1(p)$ between fixed points are those of $T_1(p)$ on $X_\ell$, by \cref{lem:fixed}(b), and \cref{ssec:tate} gives the claim on $X$; on $X''$ one adds the entries at $y$ and $zy$.
\end{proof}

\subsection{The projector}\label{ssec:projector}
We view $T\subset\SO_4^-(\F_\ell)\subset\Orth_4^-(\F_\ell)\cong\mathcal H\subset\mathcal G$; then $T$ is a maximal torus of $\mathcal G$ of order $\ell^2+1$, and $u$ is its element of order two. Let $\mathrm{sn}\colon\mathcal G\to\{\pm1\}$ be the spinor norm. As $\mathrm{sn}(u)$ is the class of $\det U$ modulo squares, $\mathrm{sn}(u)=-1$, so $\mathrm{sn}|_T$ is the character of order two of $T$; put $\vartheta'=\vartheta\cdot\mathrm{sn}|_T$. Let $C\subset T$ be the subgroup of odd order $(\ell^2+1)/2$, so that $T=C\times\langle u\rangle$. Let $R^{\mathcal G}_\eta=R_T^\eta$ be the Deligne--Lusztig character of $\mathcal G$ for a character $\eta$ of $T$. For $\eta=\vartheta,\vartheta'$, the characters $\eta^{\ell^j}$ are distinct, so $R^{\mathcal G}_\eta$ is irreducible \cite[Prop.~7.4]{DeligneLusztig}, of degree $(\ell^2-1)^2$ \cite[Prop.~2.5]{Geck}; and $R^{\mathcal G}_{\vartheta'}=\mathrm{sn}\cdot R^{\mathcal G}_\vartheta$ by the character formula, $\mathrm{sn}$ being trivial on unipotent elements. Similarly $\tau_{\vartheta'}=\mathrm{sn}\cdot\tau_\vartheta$ on $\mathcal H$.

Let $e_{\mathcal G}$ be the sum of the central primitive idempotents of $R^{\mathcal G}_\vartheta$ and $R^{\mathcal G}_{\vartheta'}$ in $\Qbar[\mathcal G]$, $e_{\mathcal H}$ that of $\tau_\vartheta$ and $\tau_{\vartheta'}$ in $\Qbar[\mathcal H]$, and $e_C=|C|^{-1}\sum_{g\in C}\vartheta(g)^{-1}g$. The coefficient of $e_{\mathcal G}$ at $g$ is $0$ if $\mathrm{sn}(g)=-1$ and $R^{\mathcal G}_\vartheta(g^{-1})/(\ell^4|C|)$ otherwise, and that of $e_{\mathcal H}$ at $h$ is $0$ or $\tau_\vartheta(h^{-1})/(\ell^2|C|)$. Let $\mathcal O\subset\overline\Q_2$ be the ring of integers of a finite extension of $\Q_2$ containing the values of these characters, and $\Bbbk$ its residue field. Then $e_{\mathcal G},e_{\mathcal H},e_C$ have coefficients in $\mathcal O$, and
\[
P=e_{\mathcal G}\,e_C
\]
is an idempotent of $\mathcal O[\mathcal G]$ invariant under conjugation by $u$. Let $\mathrm{Br}\colon\mathcal O[\mathcal G]\to\Bbbk[\mathcal H]$ keep the coefficients on $\mathcal H$ and reduce them modulo the maximal ideal. On elements invariant under conjugation by $u$ it is multiplicative: in the coefficient of a product at $h\in\mathcal H$, the terms indexed by $(a,a')$ and $(uau^{-1},ua'u^{-1})$ are equal, and these pairs coincide only for $a,a'\in\mathcal H$.

\begin{lemma}\label{lem:brauer}
$\mathrm{Br}(P)=e_{\mathcal H}e_C$, and $P$ induces on the quotient $\ker(1+\sigma)/\operatorname{im}(1+\sigma)$ of $\Fbar[X'']$ the action of $e_{\mathcal H}e_C$ on $\Fbar[X_\ell/\langle-1\rangle]$.
\end{lemma}

\begin{proof}
As $e_C\in\mathcal O[\mathcal H]$, it is enough to show $\mathrm{Br}(e_{\mathcal G})=e_{\mathcal H}$. This is Broué and Michel's theorem on the Brauer map of the idempotents of Lusztig series, followed by a step from $\SO_4^-$ to $\Orth_4^-$. The dual group of $\mathcal G$ is $\Sp_4(\F_\ell)$, and $(T,\vartheta)$ corresponds to a regular semisimple element $s^*$ of odd order in a torus of order $\ell^2+1$, whose $2$-part has order two; so the Lusztig series of the elements with odd part $s^*$ consist of $R^{\mathcal G}_\vartheta$ and $R^{\mathcal G}_{\vartheta'}$, and $e_{\mathcal G}$ is the idempotent $e^{\mathcal G}_{2,s^*}$ of \cite{BroueMichel}. The centralizer of $u$ in $\SO_5$ has identity component $\SO_4$, whose group of rational points is $\SO_4^-(\F_\ell)$. By \cite[Thm.~3.2]{BroueMichel}, for $\pi=\{2\}$ and $x=u$,
\[
\mathrm{Br}_u\bigl(e^{\mathcal G}_{2,s^*}\bigr)=e^{\SO_4^-}_{2,t^*}+e^{\SO_4^-}_{2,t^{*\ell}},
\]
the sum running over the classes of semisimple elements of the dual of $\SO_4^-(\F_\ell)$ that become conjugate to $s^*$. There are two. Indeed, as $s^*$ is regular, these classes correspond to the classes under $\SO_4^-(\F_\ell)$ of the pairs $(T',\eta)$ of a maximal torus of $\SO_4^-(\F_\ell)$ and a character of it that are conjugate to $(T,\vartheta)$ in $\mathcal G$. Such a $T'$ contains the central element $u$ of $\SO_4^-(\F_\ell)$, which is the only involution of $T'$ and of $T$, so an element of $\mathcal G$ carrying $T$ to $T'$ lies in $\mathcal H$. The rational Weyl group of $T$ has order~$4$ in $\mathcal G$ and $2$ in $\SO_4^-(\F_\ell)$ (\cref{ssec:types}), so some element of $\mathcal H\smallsetminus\SO_4^-(\F_\ell)$ normalizes $T$; hence $T'$ is conjugate to $T$ in $\SO_4^-(\F_\ell)$, and the pairs form two classes. The right side is the sum of the central idempotents of the characters $R_\vartheta,R_{\vartheta'},R_{\vartheta^\ell},R_{\vartheta'^\ell}$ of $\SO_4^-(\F_\ell)$ of \cref{ssec:types}. As $\tau_\vartheta$ is induced from $R_\vartheta$ and restricts to $R_\vartheta+R_{\vartheta^\ell}$, its central idempotent, which is supported on $\SO_4^-(\F_\ell)$, is the sum of those of $R_\vartheta$ and $R_{\vartheta^\ell}$. So the right side is $e_{\mathcal H}$.

Broué and Michel's $\mathrm{Br}_u$ is not the restriction of coefficients: it is $a\mapsto\delta^u(aS_u)$, with $S_u$ the sum of the conjugacy class of $u$ and $\delta^u(\sum_ga(g)g)=\sum_{x'}a(ux')x'$, the sum over the elements $x'$ of odd order of $\mathcal H$ \cite[\S3 and Thm.~3.1]{BroueMichel}. We compare the two on $e=e_{\mathcal G}$, modulo the maximal ideal. The coefficient $e(g)$ is $|\mathcal G|^{-1}$ times the character of the projective module $\mathcal O[\mathcal G]e$ at $g^{-1}$, so it vanishes when $g$ has even order, and at the elements of even order of $\mathcal H$ both maps give~$0$. For $h\in\mathcal H$ of odd order, the coefficient of $\delta^u(eS_u)$ at $h$ is $\sum_ve(uhv)$, over the conjugates $v$ of $u$ in $\mathcal G$. The terms of $v$ and $uvu$ are equal, as $e$ is a class function and $h$ commutes with $u$, so modulo~$2$ only the $v\in\mathcal H$ remain. Such a $v\ne u$ preserves the line $\F_\ell\bar w$ fixed by $u$ and acts on it by $-1$, an involution conjugate to $u$ being determined by its fixed line; $h$, of odd order, acts on it trivially, so $uhv$ acts on it by $-1$, has even order, and $e(uhv)=0$. Only $v=u$ remains, with the term $e(h)$. So $\mathrm{Br}(e_{\mathcal G})=e_{\mathcal H}$; the comparison is for this idempotent only.

For the second statement, let $x,y\in X^\sigma$, and write $[x]=\{x,zx\}$. As $P$ commutes with the action of $u$, it acts on $\mathcal O[X'']$, the functions on $X$ invariant under $z$, and its coefficient at $([y],[x])$ is the sum of the coefficients of $P$ at the $a\in\mathcal G$ with $x\cdot a\in\{y,zy\}$. As $\sigma(x\cdot a)=x\cdot uau^{-1}$ and $\sigma$ fixes $y$ and $zy$, conjugation by $u$ preserves this set of $a$ and the coefficients of $P$. So modulo~$2$ only the $a\in\mathcal H$ remain, and by \cref{ssec:tate} the induced operator is $\mathrm{Br}(P)$, acting through the right action of $\mathcal H$ on $X^\sigma/\langle z\rangle$, which is that of $\Orth_4^-(\F_\ell)$ on $X_\ell/\langle-1\rangle$ by \cref{lem:fixed}(b).
\end{proof}

\subsection{Weights}\label{ssec:weights}
As $T=C\times\langle u\rangle$ and $\vartheta(u)=1$, the subspace of a representation on which $T$ acts by $\vartheta$ is the subspace on which $C$ acts by $\vartheta|_C$ and $u$ trivially, the one that $e_C$ and the action of $u$ cut out.

\begin{lemma}\label{lem:weights}
The subspaces on which $T$ acts by $\vartheta$ have dimension $\ell^2-4$ in $R^{\mathcal G}_\vartheta$, $\ell^2-1$ in $R^{\mathcal G}_{\vartheta'}$, $3$ in $\tau_\vartheta$ and $0$ in $\tau_{\vartheta'}$.
\end{lemma}

\begin{proof}
We use the character formula for $R_T^\eta$ displayed in the proof of \cite[Lemma~8.3]{Geck}, at the elements of $T$. Every $t\in T\smallsetminus\{1,u\}$ is regular in $\mathcal G$ and in $\SO_4^-(\F_\ell)$, with centralizer $T$, so $R^{\mathcal G}_\eta(t)=\sum_{j=0}^3\eta(t)^{\ell^j}$, and $R_\eta(t)=-\eta(t)-\eta(t)^{-1}$ for the character $R_\eta=-R_T^\eta$ of $\SO_4^-(\F_\ell)$. As $u$ is central in $\SO_4^-(\F_\ell)$, $R_\eta(u)=\eta(u)(\ell^2-1)$. In $\mathcal G$, the elements $x$ with $x^{-1}ux\in T$ are those of $\mathcal H$, of twice the order of $\SO_4^-(\F_\ell)$, so $R^{\mathcal G}_\eta(u)=2\eta(u)Q(1)$, where $Q(1)=R_T^\eta(1)=-(\ell^2-1)$ on $\SO_4^-(\F_\ell)$ \cite[Prop.~2.5]{Geck}. Finally $R^{\mathcal G}_\eta(1)=(\ell^2-1)^2$ and $R_\eta(1)=\ell^2-1$. A nontrivial character $\chi$ of $T$ has $\sum_{t\ne1,u}\chi(t)=-1-\chi(u)$, and among the characters $\eta^{\pm\ell^j}$ only $\vartheta$ itself equals $\vartheta$; the characters $\vartheta'^{\pm\ell^j}\vartheta^{-1}$ take the value $-1$ at $u$. Summing against $\vartheta^{-1}$ over $T$, of order $\ell^2+1$, gives
\[
(\ell^2-1)^2-2(\ell^2-1)+(\ell^2-1)-6=(\ell^2-4)(\ell^2+1),\qquad(\ell^2-1)^2+2(\ell^2-1)=(\ell^2-1)(\ell^2+1)
\]
for $R^{\mathcal G}_\vartheta$ and $R^{\mathcal G}_{\vartheta'}$, and $2(\ell^2-1)-(\ell^2-3)=\ell^2+1$, $2(\ell^2-1)+4=2(\ell^2+1)$, $0$, $0$ for $R_\vartheta$, $R_{\vartheta^\ell}$, $R_{\vartheta'}$, $R_{\vartheta'^\ell}$. As $\tau_\eta$ restricts to $R_\eta+R_{\eta^\ell}$ on $\SO_4^-(\F_\ell)\supset T$, this gives the four dimensions.
\end{proof}

\subsection{The count}\label{ssec:count}
Let $M'_\vartheta=\mathrm{Hom}_{\mathcal G}(R^{\mathcal G}_\vartheta,\Qbar[X])$, the space of forms on $G'$ of type $R^{\mathcal G}_\vartheta$ at $\ell$, level $K'_p$ at $p\ne\ell$ and trivial at~$\infty$, with the operators $T'_1(p)$; similarly $M'_{\vartheta'}$. Recall that $M_\vartheta=\mathrm{Hom}_{\Orth_4^-(\F_\ell)}(\tau_\vartheta,\Qbar[X_\ell])$ (\cref{ssec:types}).

\begin{proposition}\label{prop:count}
For every $p\nmid2\ell r$, the algebraic integers $\tr(T'_1(p)\mid M'_\vartheta)$ and $\tr(T_1(p)\mid M_\vartheta)$ are congruent modulo the maximal ideal of $\mathcal O$.
\end{proposition}

\begin{proof}
Apply \eqref{eq:tate} to $Y=T'_1(p)P$ on $\Fbar[X'']$, the reduction of $\mathcal O[X'']$, which over $\Qbar$ is the space $\Qbar[X]^z$ of functions invariant under $u$. As $\Qbar[X]=\bigoplus_RM'_R\otimes R$ over the irreducible representations $R$ of $\mathcal G$, by \cref{lem:weights} the trace of $Y$ in characteristic zero is
\[
(\ell^2-4)\tr\bigl(T'_1(p)\mid M'_\vartheta\bigr)+(\ell^2-1)\tr\bigl(T'_1(p)\mid M'_{\vartheta'}\bigr).
\]
By \cref{lem:neighbors,lem:brauer}, $Y$ induces $T_1(p)\,e_{\mathcal H}e_C$ on $\Fbar[X_\ell/\langle-1\rangle]$, the reduction of the space $\mathcal O[X_\ell]^{-1}$ of functions invariant under $-1$, on which the trace in characteristic zero is $3\tr(T_1(p)\mid M_\vartheta)$, again by \cref{lem:weights}. As $\ell^2-4$ and $3$ are odd and $\ell^2-1$ is even, \eqref{eq:tate} gives the congruence.
\end{proof}

\section{Parameters on the definite \texorpdfstring{$\mathrm{SO}_6$}{SO6}}\label{sec:so6}

This section proves \cref{thm:parity}. By \cref{prop:count} it is enough to read the trace of $T'_1(p)$ on $M'_\vartheta$, modulo~$2$, as a trace on $M_\theta$; these are steps \ref{step:local}--\ref{step:satake} of the introduction. We keep the notation of \cref{sec:parity}: $\ell\ge7$, $r$, $M$, $G'=\SO(M\otimes\Q)$, $D=-\ell r$, $\mathcal G=\SO_5(\F_\ell)$ and $X$. Let $\vartheta\ne1$ be a character of $T$ of odd order $d$, and let $\theta$ be the character of order $d$ with $\theta^{1+\ell}=\vartheta$. Characters of $\Q_v^\times$ are identified with characters of $W_{\Q_v}$ by class field theory; $\nu$ is the unramified quadratic character, and $\chi_D$ is the quadratic character of $\Q(\sqrt D)$ and each of its local components. For $w\ge1$, $\mathcal I_w$ is the representation of $W_\R$ induced from the character $z\mapsto(z/|z|)^w$ of $\C^\times$; its determinant is $\mathrm{sgn}^{w+1}$. As in \cref{ssec:local5}, $\tilde\vartheta$ is the character $z\mapsto\vartheta(z^{\ell^2-1})$ of $\F_{\ell^4}^\times$, a character of tame inertia at~$\ell$.

The group $\Orth(\overline M)=\mathcal G\times\{\pm1\}$ acts on $X$, and $-1$ acts trivially (\cref{ssec:M}). Let $\tau'_\pm$ be the representation of $\Orth(\overline M)$ which is $R^{\mathcal G}_\vartheta$ on $\mathcal G$ and $\pm1$ on $-1$, viewed as a representation of $K'_\ell$. Then $M'_\vartheta=\mathrm{Hom}_{\Orth(\overline M)}(\tau'_+,\Qbar[X])$. As $G'(\R)$ is compact, $\Qbar[X]\otimes\C$ is the space of automorphic forms on $G'$ invariant under $K'^1_\ell\prod_{p\ne\ell}K'_p$, so
\begin{equation}\label{eq:Mprime}
M'_\vartheta\otimes\C\cong\bigoplus_\pi m(\pi)\,\mathrm{Hom}_{K'_\ell}(\tau'_+,\pi_\ell)\otimes\bigotimes_{p\ne\ell}\pi_p^{K'_p},
\end{equation}
the sum running over the automorphic representations $\pi$ of $G'$ with $\pi_\infty$ trivial, of multiplicity $m(\pi)$, and $T'_1(p)$ acting on $\pi_p^{K'_p}$.

\subsection{The packet at \texorpdfstring{$\ell$}{l}}\label{ssec:packet6}
The group $G'(\Q_\ell)$ is the quasi-split $\SO_6$ of the ramified discriminant $D$, and $K'_\ell$, the stabilizer of $M\otimes\Z_\ell$, is the normalizer of a maximal parahoric subgroup with connected reductive quotient $\mathcal G\times\SO_1(\F_\ell)$ \cite[\S\S2--3]{LustStevens}. Its $L$-parameters are orthogonal of dimension~$6$ with determinant $\chi_D$ \cite[\S3.2]{AtobeGan}.

\begin{lemma}\label{lem:local6}
Let $\pi'_\pm=\mathrm{c}\text{-}\mathrm{Ind}_{K'_\ell}^{G'(\Q_\ell)}\tau'_\pm$.
\begin{enumerate}
\item The representation $\pi'_\pm$ is irreducible and supercuspidal, every irreducible representation of $G'(\Q_\ell)$ containing $\tau'_\pm$ is $\pi'_\pm$, and $\mathrm{Hom}_{K'_\ell}(\tau'_\pm,\pi'_\pm)$ is a line.
\item The $L$-parameter of $\pi'_\pm$ is $D_\vartheta\oplus\xi\oplus\xi'$, without monodromy, where $D_\vartheta$ is the irreducible orthogonal tame representation of $W_{\Q_\ell}$ of dimension~$4$ with inertia characters $\tilde\vartheta^{\pm1},\tilde\vartheta^{\pm\ell}$, $\det D_\vartheta=\nu$, and $\{\xi,\xi'\}$ is $\{1,\nu\chi_D\}$ or $\{\nu,\chi_D\}$.
\item The representations $\pi'_+$ and $\pi'_-$ lie in different $L$-packets. The packet of each of the two parameters of \textup{(b)} contains exactly one of them, once.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The characters $\vartheta^{\ell^j}$ are distinct and $T$ lies in no proper rational parabolic subgroup of $\mathcal G$, so $R^{\mathcal G}_\vartheta$ is irreducible \cite[Prop.~7.4]{DeligneLusztig} and cuspidal \cite[Thm.~8.3]{DeligneLusztig}. The three statements follow as in the proof of \cref{lem:local5}, from \cite[Prop.~6.6]{MoyPrasad} and Frobenius reciprocity.

(b) For a self-dual irreducible cuspidal representation $\varsigma$ of some $\GL_n(\Q_\ell)$ let $s(\varsigma)\ge0$ be the reducibility point of the induction of $\varsigma|\det|^s\otimes\pi'_\pm$ \cite[Thm.~4.1]{LustStevens}. By Mœglin's theorem \cite[\S3.2, Théorème]{Moeglin14}, recalled as (1.1) in \cite{LustStevens}, the pairs $(\varsigma,a)$ with $a\ge1$ and $2s(\varsigma)-a-1\in2\Z_{\ge0}$ form a finite set $\mathrm{Jord}$ with $\sum an_\varsigma=6$, and the packet of $\pi'_\pm$ has the parameter $\bigoplus_{\mathrm{Jord}}\varphi_\varsigma\otimes\mathrm{St}_a$, with $\varphi_\varsigma$ the parameter of $\varsigma$ and $\mathrm{St}_a$ the irreducible representation of $\mathrm{SL}_2(\C)$ of dimension~$a$ \cite[\S\S3.2 and 6.3]{Moeglin14}. For $\varsigma$ of depth zero let $\varsigma'$ be its other self-dual unramified twist; then $\{s(\varsigma),s(\varsigma')\}=\{|f_1\pm f_2|/2n\}$ \cite[(5.1)]{LustStevens}, where $f_1,f_2$, the exponents in the quadratic relations $(T_i-\ell^{f_i})(T_i+1)=0$ of the Hecke algebra of the cover of $\varsigma\otimes\pi'_\pm$ \cite[\S5]{LustStevens}, are read off from the cuspidal representations $R^{\mathcal G}_\vartheta$ of $\SO_5(\F_\ell)$ and $1$ of $\SO_1(\F_\ell)$ by \cite[\S6(ii) and the table of \S7.6]{LustStevens}. For $n=1$ this needs $\pi'_\pm$ to be normalized by $\Orth(M\otimes\Q_\ell)$ \cite[\S5 and Remark~4.2]{LustStevens}. It is: the reflection $s_w$ preserves $M\otimes\Z_\ell$ and acts on $\Orth(\overline M)$ by conjugation by $\bar s_w=-u$, which is inner, so $\pi'_\pm\circ\mathrm{Ad}(s_w)\cong\pi'_\pm$.

With the identification fixed in the proof of \cref{lem:local5}, the character $R^{\mathcal G}_\vartheta$ lies in the Lusztig series of a semisimple element of $\Sp_4(\F_\ell)$ whose characteristic polynomial $Q$ is, as there, that of the cuspidal representation of $\GL_4(\F_\ell)$ attached to $\tilde\vartheta$, irreducible of degree~$4$. For the two self-dual depth-zero cuspidal representations $\varsigma,\varsigma'$ of $\GL_4(\Q_\ell)$ attached to $Q$, the table gives $f_1=(2\cdot1+1)\cdot4/2=6$ and $f_2=4/2=2$, so $\{s(\varsigma),s(\varsigma')\}=\{1,\tfrac12\}$. For the quadratic characters attached to $X-1$, namely $1$ and $\nu$, and to $X+1$, namely $\chi_D$ and $\nu\chi_D$, the finite groups are $\SO_7$ and $\SO_3$ and $f_1=f_2=1$, so the reducibility points are $\{1,0\}$. Hence $\mathrm{Jord}$ contains one pair $(\varsigma_Q,1)$ with $\varsigma_Q\in\{\varsigma,\varsigma'\}$, one of $(1,1),(\nu,1)$ and one of $(\chi_D,1),(\nu\chi_D,1)$; these already give $\sum an_\varsigma=6$, so $\mathrm{Jord}$ consists of them, and there is no monodromy. By Adrian and Roe \cite[Prop.~3.4]{AdrianRoe} the parameters of $\varsigma$ and $\varsigma'$ are induced from the unramified quartic extension and have inertia characters $\tilde\vartheta^{\pm1},\tilde\vartheta^{\pm\ell}$; that of $\varsigma_Q$ is orthogonal, as an irreducible summand of multiplicity one of an orthogonal parameter. Call it $D_\vartheta$. Frobenius permutes the four inertia eigenlines cyclically; in a basis $v,Fv,F^2v,F^3v$ with $F^4v=cv$, the invariant symmetric form pairs $v$ with $F^2v$, and $(v,F^2v)=(F^2v,F^4v)=c\,(v,F^2v)$ gives $c=1$. So $\det F=-1$, while inertia has determinant $1$: $\det D_\vartheta=\nu$. As the parameter has determinant $\chi_D$, the two characters $\xi,\xi'$ have product $\nu\chi_D$, which leaves the two cases.

(c) The members of a bounded $L$-packet of $G'(\Q_\ell)$, taken up to the outer automorphism, have the same central character \cite[Prop.~3.12 and the paragraph before Prop.~6.27]{Xu}. The central element $-I_6\in K'_\ell$ acts on $\pi'_\pm$ by $\pm1$, so they lie in different packets, and by (b) each lies in one of the two. The packets are in bijection with characters of a component group \cite[Thm.~3.3]{AtobeGan}, and $\pi'_\pm$ is fixed by the outer automorphism, so it occurs once.
\end{proof}

\subsection{The auxiliary prime}\label{ssec:auxiliary}
When $\ell\equiv1\pmod4$, so that $r>1$, the group $K'_r$ is not hyperspecial, and we need the representations with $K'_r$-fixed vectors. Over $\Z_r$, $M=H_1\perp H_2\perp B$ with hyperbolic planes $H_1,H_2$, with bases $e_i,f_i$, and a binary lattice $B$ whose Jordan components are a unimodular line and an $r$-modular line. Then $B\otimes\Q_r$ is anisotropic, $\Q_r(\sqrt D)$ is ramified, and $\SO(B\otimes\Q_r)\cong\Q_r(\sqrt D)^1$, the norm-one elements, which preserve $B$. Let $P_0$ be the stabilizer of the flag $\Q_re_1\subset\Q_re_1+\Q_re_2$, with Levi subgroup $T_0=\mathrm{GL}_1^2\times\SO(B)$, so $T_0(\Q_r)=(\Q_r^\times)^2\times\Q_r(\sqrt D)^1$ and $T_0(\Q_r)\cap K'_r=(\Z_r^\times)^2\times\Q_r(\sqrt D)^1$. Let $K^\circ\subset K'_r$ be the parahoric subgroup whose reductive quotient is the $\SO_5$ of the unimodular summand $H_1\perp H_2\perp B_0$ of $M\otimes\Z_r$, $B_0$ the unimodular line of $B$. The signed permutations of the two hyperbolic pairs lie in $K^\circ$, an exchange of determinant $-1$ composed with the reflection in $B_0$, so its reductive quotient has the full relative Weyl group of $G'(\Q_r)$, $K^\circ$ is a special maximal parahoric subgroup, and $G'(\Q_r)=P_0(\Q_r)K^\circ$ \cite[\S3]{Haines}. For a character $\chi$ of $T_0(\Q_r)$ let $I(\chi)$ be its normalized induction to $G'(\Q_r)$. By the Iwasawa decomposition, $I(\chi)^{K'_r}$ is a line if $\chi$ is trivial on $T_0(\Q_r)\cap K'_r$, and zero otherwise; then $\chi=(a,b,1)$ with $a,b$ unramified characters of $\Q_r^\times$, and we write $\pi_\chi$ for the unique constituent of $I(\chi)$ with $K'_r$-fixed vectors and $\varphi_\chi=a\oplus a^{-1}\oplus b\oplus b^{-1}\oplus1\oplus\chi_D$.

\begin{lemma}\label{lem:stabilizer}
Let $r>1$.
\begin{enumerate}
\item If $\pi$ is an irreducible representation of $G'(\Q_r)$ with $\pi^{K'_r}\ne0$, then $\pi=\pi_\chi$ for some $\chi$ as above, and the $L$-parameter of $\pi_\chi$ is $\varphi_\chi$, without monodromy.
\item For unramified $a,b$, the $L$-packet of $\varphi_\chi$ has exactly one member with $K'_r$-fixed vectors, and they form a line.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) As $\pi^{K^\circ}\supset\pi^{K'_r}\ne0$, Haines's description of the representations with vectors fixed by a special maximal parahoric subgroup \cite[Prop.~3.1]{Haines} makes $\pi$ a constituent of some $I(\chi)$. Taking $K'_r$-invariants is exact, so $I(\chi)^{K'_r}\ne0$, $\chi=(a,b,1)$ and $\pi=\pi_\chi$. For the parameter we follow Langlands's classification. Replacing $\chi$ by a Weyl conjugate, which does not change the constituents of $I(\chi)$, write $a=a_u|\cdot|^{t_1}$, $b=b_u|\cdot|^{t_2}$ with $a_u,b_u$ unitary and $t_1\ge t_2\ge0$. Let $P=M_PU_P\supset P_0$ be the parabolic subgroup whose Levi subgroup $M_P$ carries the roots on which $(t_1,t_2)$ vanishes. Then $I(\chi)$ is induced from $\sigma_0\otimes\chi_+$, where $\sigma_0$ is the unitary induction of $(a_u,b_u,1)$ to $M_P(\Q_r)$, a direct sum of tempered representations of which exactly one, $\sigma$, has nonzero $(M_P\cap K'_r)$-fixed vectors, and $\chi_+$ is the positive character $|\cdot|^{t_1}\otimes|\cdot|^{t_2}$. The standard module $I_P(\sigma\otimes\chi_+)\subset I(\chi)$ contains the $K'_r$-fixed line of $I(\chi)$. Its unique irreducible quotient is the image of the intertwining operator $J_{\bar P|P}$ \cite[Cor.~3.2(ii)]{Konno}, and $J_{\bar P|P}$ multiplies the $K'_r$-fixed vector by a scalar, computed as follows. By induction in stages and the standard factorization along a reduced word, $J_{\bar P|P}$ is the composite of rank-one intertwining operators between unramified principal series, one for each root of $U_P$. The $K'_r$-fixed vectors of each of these form a line, so each operator carries the normalized fixed vector to a multiple of the next, an integral over the root subgroup that we compute in the rank-one subgroup of the root: $\mathrm{SL}_2(\Q_r)$ for $e_1\pm e_2$, and for $e_1,e_2$ the image of $\mathrm{SL}_2(\Q_r(\sqrt D))$, acting on the Hermitian matrices of size~$2$ over $\Q_r(\sqrt D)$ by $X\mapsto gXg^*$, with kernel $\{\pm1\}$; this map is an isomorphism on root subgroups, so we take the integral on $\mathrm{SL}_2(\Q_r(\sqrt D))$ itself. Both residue fields have $r$ elements; the points of the root subgroup in the ring of integers contribute $1$ to the integral, and those of valuation $-j$ contribute $(1-r^{-1})z^j$, where $z$ is the value of $\chi$ at the image of $\mathrm{diag}(\varpi,\varpi^{-1})$ for a uniformizer $\varpi$ of $\Q_r$, resp.\ $\Q_r(\sqrt D)$. So each factor is $1+(1-r^{-1})\sum_{j\ge1}z^j=(1-r^{-1}z)/(1-z)$, with $|z|<1$ as $(t_1,t_2)$ is positive on the roots of $U_P$, and does not vanish. So $\pi_\chi$ is that quotient. By \cite[Thm.~3.3 with Desideratum~3.2(6)]{AtobeGan}, $\sigma$ lies in the tempered packet of the restriction of $\varphi_\chi$ to the unitary part, the trivial character of $\Q_r(\sqrt D)^1$ having parameter $1\oplus\chi_D$, and by Desideratum~3.2(7) of the same theorem the parameter of $\pi_\chi$ is $\varphi_\chi$, without monodromy.

(b) The representation $\pi_\chi$ is in the packet, and $\dim\pi_\chi^{K'_r}\le\dim I(\chi)^{K'_r}=1$. If another member $\pi'$ had $K'_r$-fixed vectors, then $\pi'=\pi_{\chi'}$ by (a), with $\varphi_{\chi'}=\varphi_\chi$; so $\chi'$ is a Weyl conjugate of $\chi$, $I(\chi')$ and $I(\chi)$ have the same constituents, and $\pi'=\pi_\chi$.
\end{proof}

\subsection{Central signs on \texorpdfstring{$\mathrm{Sp}_4$}{Sp4}}\label{ssec:signs}
For a prime $v$, let $\mathrm{pr}\colon\GSp_4(\C)\to\SO_5(\C)$ be the projection, with kernel the scalars, and say that an $L$-parameter $P\colon W_{\Q_v}\times\mathrm{SL}_2(\C)\to\SO_5(\C)$ \emph{lifts} if $P=\mathrm{pr}\circ\Phi$ for some $\Phi$ with values in $\Sp_4(\C)$.

\begin{lemma}\label{lem:lift}
\begin{enumerate}
\item Let $v$ be a prime and $\sigma$ an irreducible representation of $\Sp_4(\Q_v)$ with $L$-parameter $P$. Then $\sigma(-I)=1$ if $P$ lifts, and $\sigma(-I)=-1$ otherwise.
\item For a quadratic character $\chi$ of $\Q_\ell^\times$, $\chi D_\vartheta\oplus\nu$ lifts if and only if $\chi$ is unramified.
\item Let $v=r>1$ and let $P$ be tame, without monodromy, with inertia acting by $-1$ on a subspace of dimension~$4$ and trivially on a line $L$. Then $P$ lifts if and only if Frobenius acts on $L$ by $+1$. At every prime, an unramified parameter lifts.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) There is an irreducible representation $\tilde\sigma$ of $\GSp_4(\Q_v)$ whose restriction contains $\sigma$, and for its parameter $\tilde\varphi$ one has $P=\mathrm{pr}\circ\tilde\varphi$ \cite[\S8.1 and Thm.~8.1.2]{GeeTaibi}. So $\sigma(-I)=\omega_{\tilde\sigma}(-1)=\mathrm{sim}(\tilde\varphi)(-1)$ \cite[Main Thm.~(iii)]{GanTakeda}. The lifts of $P$ to $\GSp_4(\C)$ are the twists $\tilde\varphi\otimes\eta$, of similitude $\mathrm{sim}(\tilde\varphi)\eta^2$, and a character of $\Q_v^\times$ is a square if and only if it is trivial on $-1$, as $-1$ is the element of order two of the cyclic group of roots of unity in $\Q_v^\times$ and the other factors of $\Q_v^\times$ have divisible character groups. So $P$ lifts if and only if $\mathrm{sim}(\tilde\varphi)(-1)=1$.

(b) Suppose $\Phi$ lifts $\chi D_\vartheta\oplus\nu$. Wild inertia, a pro-$\ell$ group, maps into $\{\pm1\}$, hence trivially. Let $x^{\pm1},y^{\pm1}$ be the characters of tame inertia on $\Phi$; then $\{xy,x/y,y/x,1/xy\}$ is $\{\eta\tilde\vartheta^{\pm1},\eta\tilde\vartheta^{\pm\ell}\}$, with $\eta=\chi|_{I_{\Q_\ell}}$. So $x^2=(xy)(x/y)$ and $y^2$ have odd order, and $x=x_0x_2$, $y=y_0y_2$ with $x_0,y_0$ of odd order and $2$-parts $x_2,y_2\in\{1,\epsilon_I\}$, $\epsilon_I$ the quadratic character of tame inertia, with $x_2y_2=\eta$. If $\eta\ne1$, then $x_2\ne y_2$; Frobenius acts on these characters by $c\mapsto c^\ell$, preserving $2$-parts, so it preserves $\{x^{\pm1}\}$ and $\{y^{\pm1}\}$, and $x^{\ell^2}=x$, $y^{\ell^2}=y$. Then $(xy)^{\ell^2}=xy$, whereas $(\eta\tilde\vartheta^{\ell^j})^{\ell^2}=\eta\tilde\vartheta^{-\ell^j}\ne\eta\tilde\vartheta^{\ell^j}$. Conversely let $\chi$ be unramified, so $\chi D_\vartheta\cong D_\vartheta$. Let $K_4\supset K_2$ be the unramified extensions of $\Q_\ell$ of degrees $4$ and~$2$, and $\zeta$ the tame character of $K_4^\times$ with $\zeta|_{\mathcal O_{K_4}^\times}=\tilde\theta$ and $\zeta(\ell)=-1$. It is trivial on $\mathcal O_{K_2}^\times$, as $\tilde\theta$ is trivial on $\F_{\ell^2}^\times$, so $\zeta|_{K_2^\times}$ is the character of $K_4/K_2$, $\mathrm{Ind}_{K_4}^{K_2}\zeta$ has determinant~$1$, and $\Phi=\mathrm{Ind}_{K_2}^{\Q_\ell}\mathrm{Ind}_{K_4}^{K_2}\zeta$ is symplectic. Its inertia characters are $\tilde\theta^{\pm1},\tilde\theta^{\pm\ell}$, so those of $\mathrm{pr}\circ\Phi=\wedge^2\Phi\ominus1$ are $\tilde\theta^{\pm(1+\ell)}=\tilde\vartheta^{\pm1}$, $\tilde\theta^{\pm(1-\ell)}=\tilde\vartheta^{\mp\ell}$, using $\tilde\theta^{\ell^2}=\tilde\theta^{-1}$, and $1$. The four nontrivial ones are permuted transitively by Frobenius, so they span an irreducible orthogonal summand with the inertia characters of $D_\vartheta$, which is $D_\vartheta$ since the argument in (b) of \cref{lem:local6} fixes $F^4$; the last line is $\nu$, as $\mathrm{pr}\circ\Phi$ has determinant~$1$.

(c) Let $t$ be a generator of tame inertia and $F$ an arithmetic Frobenius. If $P=\mathrm{pr}\circ\Phi$, then $g=\Phi(t)$ has eigenvalues $\alpha^{\pm1},\beta^{\pm1}$ with $\alpha\beta=\alpha/\beta=-1$, so $g=\pm(1_{V_+}\oplus-1_{V_-})$ with nondegenerate planes $V_\pm$, and $h=\Phi(F)$ satisfies $hgh^{-1}=g^r=g$, so $h\in\Sp(V_+)\times\Sp(V_-)$, which acts trivially on $\wedge^2V_+$ and $\wedge^2V_-$ and so on the line $L$ fixed by $\mathrm{pr}(g)$. Conversely, if $P(F)$ is $+1$ on $L$, it lies in $\SO(L^\perp)$, the image of $\Sp(V_+)\times\Sp(V_-)$; lifting it to $h$ there and $P(t)$ to $g$ gives a lift. An unramified $P$ lifts, as $\Sp_4(\C)\to\SO_5(\C)$ is surjective.
\end{proof}

\subsection{The multiplicity formula}\label{ssec:taibi}
Let $\mathcal S_\vartheta$ be the set of cuspidal automorphic representations $\Pi$ of $\GL_5(\A_\Q)$ with $\Pi^\vee\cong\Pi$, central character $\omega_\Pi=1$, $\Pi_p$ unramified at every prime $p\ne\ell$, $\Pi_\ell$ with parameter $D_\vartheta\oplus\nu$ and $\Pi_\infty$ with parameter $\mathcal I_4\oplus\mathcal I_2\oplus1$. For $p\nmid2\ell r$ and $\Pi\in\mathcal S_\vartheta$ let $\lambda_p(\Pi)$ be the eigenvalue of $T'_1(p)$ on the $K'_p$-fixed line of the unramified representation of $G'(\Q_p)$ with parameter $\chi_D\oplus\Pi_p$.

\begin{proposition}\label{prop:taibi}
For every $p\nmid2\ell r$, $\tr(T'_1(p)\mid M'_\vartheta)\equiv\sum_{\Pi\in\mathcal S_\vartheta}\lambda_p(\Pi)$ modulo $2$ in the ring of algebraic integers.
\end{proposition}

\begin{proof}
We apply Taïbi's formula \cite[Thm.~4.0.1, (9)]{Taibi} to $G'$, with $S=\{\infty\}$ and the infinitesimal character $(2,1,0)$ of the trivial representation of $G'(\R)$, and with the test function $f=\prod_vf_v$ whose trace on an automorphic representation $\pi$ is the trace of $T'_1(p)$ on the corresponding summand of \eqref{eq:Mprime}: at $\ell$ the projector to the $\tau'_+$-isotypic part divided by $\dim\tau'_+=(\ell^2-1)^2$, whose trace on $\pi_\ell$ is the dimension of $\mathrm{Hom}_{K'_\ell}(\tau'_+,\pi_\ell)$, at $p$ the operator $T'_1(p)$, at other primes the characteristic function of $K'_q$ normalized to volume one. As $G'(\R)$ is compact, the formula describes all automorphic representations \cite[Remark~4.0.2(2)]{Taibi}. Each $f_v$ is invariant under conjugation by the reflection $s_w$, which lies in $\Orth(M\otimes\Z_v)$ and has determinant $-1$, so its orbital integrals are invariant under the outer automorphism, as the formula requires; at $\ell$ this is the computation in (b) of \cref{lem:local6}. The formula, applied over $\C$, writes $\tr(T'_1(p)\mid M'_\vartheta)$ as a sum over discrete parameters $\dot\psi$ up to conjugation, each term being an integer count of products of local members times an eigenvalue of $T'_1(p)$ on $\Z[X]$, so an algebraic integer.

Let $\psi$ contribute. Its member at $\ell$ contains $\tau'_+$, so it is $\pi'_+$ by \cref{lem:local6}(a). All members of a local Arthur packet have the same infinitesimal parameter \cite[\S4.1, Proposition]{Moeglin09}, \cite[\S8, after (8.1)]{HLL}, and that of $\pi'_+$ is bounded and without monodromy by \cref{lem:local6}(b). A summand $\varphi|\cdot|^x\otimes\mathrm{St}_a\otimes\mathrm{St}_b$ of $\psi_\ell$ in the form \cite[(3.1)]{HLL} contributes the exponents $x+\tfrac{a-1}2-j+\tfrac{b-1}2-k$, $0\le j<a$, $0\le k<b$, which must all vanish; so $a=b=1$ and $x=0$. Hence $\psi$ has no Arthur $\mathrm{SL}_2$, $\psi=\boxplus_i\pi_i$ with cuspidal self-dual $\pi_i$ on $\GL_{n_i}$, and $\psi_\ell=D_\vartheta\oplus\xi\oplus\xi'$. At $p\nmid\ell r$ the member is unramified, so $\psi_p$ is unramified \cite[\S6.4, Proposition]{Moeglin09}, \cite[(3.7)]{HLL}. At $\infty$, $\psi_\infty$ is an Adams--Johnson parameter \cite[Thm.~4.0.1]{Taibi}; without Arthur $\mathrm{SL}_2$ it is the discrete parameter $\mathcal I_4\oplus\mathcal I_2\oplus1\oplus\mathrm{sgn}$ with infinitesimal character $(2,1,0)$ and determinant $\chi_D(-1)=-1$ on $-1$, and its packet is the trivial representation alone \cite[Remark~3.2.2]{Taibi}. The determinant of $\psi$ is $\chi_D$. As $D_\vartheta$ is irreducible, it lies in one $\pi_{1,\ell}$, and $n_1\ge4$.

\emph{Even blocks.} If $\psi$ is cuspidal on $\GL_6$ or of type $4+2$, all its blocks have even dimension and $m_\psi=2$. As our $f$ is invariant under the outer automorphism, Taïbi's formula can be written, as Arthur's \cite[Thm.~1.5.2]{Arthur}, with the multiplicity $m_\psi$ \cite[Remark~4.0.2(1)]{Taibi}; so the contribution of $\psi$ is $m_\psi$ times an algebraic integer, and it is $0$ modulo~$2$.

\emph{Type $4+1+1$.} Then $\pi_{1,\ell}=D_\vartheta$, so the central character $\omega$ of $\pi_1$, which is quadratic, is $\nu$ at $\ell$; it is unramified at every $p\nmid\ell r$. If $r=1$, then $\omega\in\{1,\chi_{-\ell}\}$, and neither is $\nu$ at $\ell$. If $r>1$, then $\omega\in\{1,\chi_\ell,\chi_{-r},\chi_D\}$, and $\omega=\chi_{-r}$, the only one which is unramified at $\ell$ with value $(-r/\ell)=-1$ at $\ell$. But at $\infty$ the two characters of $\psi$ take the summands $1\oplus\mathrm{sgn}$, so $\pi_{1,\infty}=\mathcal I_4\oplus\mathcal I_2$ and $\omega$ is even, while $\chi_{-r}$ is odd. So this type does not occur.

\emph{Type $5+1$.} Write $\psi=\chi_a\boxplus\chi_b\Pi$ with $\Pi$ cuspidal orthogonal on $\GL_5$, $\omega_\Pi=1$, and $\chi_a,\chi_b$ quadratic with $\chi_a\chi_b=\chi_D$. At $p\nmid\ell r$, $\chi_a$ and $\chi_b=\chi_a\chi_D$ are unramified, as $D\equiv1\pmod4$. At $\ell$, $\chi_b\Pi_\ell=D_\vartheta\oplus\nu\chi_b$ by determinants, so
\[
\Pi_\ell=\chi_bD_\vartheta\oplus\nu,\qquad\psi_\ell=D_\vartheta\oplus\chi_a\oplus\nu\chi_b .
\]
The parameter $\Pi$ is a discrete parameter of the split $\Sp_4$ with trivial centralizer, and $\Pi_\infty=\mathcal I_4\oplus\mathcal I_2\oplus1$ is a discrete series parameter, as $\mathcal I_2\otimes\mathrm{sgn}\cong\mathcal I_2$ and $\det\Pi_\infty=1$. By Arthur's multiplicity formula for $\Sp_4$ \cite[Thm.~1.5.2]{Arthur}, the representation $\sigma=\bigotimes_v\sigma_v$ with $\sigma_v$ in the packet of $\Pi_v$, unramified at $p\nmid\ell r$, and $\sigma_\infty$ the holomorphic discrete series of scalar weight~$3$, is automorphic. The central element $-I\in\Sp_4(\Q)$ acts trivially on automorphic forms, so $\prod_v\sigma_v(-I)=1$. Here $\sigma_\infty(-I)=1$, as $-I$ acts on the lowest $K$-type $\det^3$ by $(-1)^6$, and $\sigma_p(-I)=1$ for $p\nmid\ell r$ by \cref{lem:lift}(a),(c). So $\sigma_\ell(-I)\sigma_r(-I)=1$, the second factor being absent if $r=1$.

If $r=1$, then $\chi_b\in\{1,\chi_{-\ell}\}$, and $\chi_b=\chi_{-\ell}$ would give $\sigma_\ell(-I)=-1$ by \cref{lem:lift}(a),(b). If $r>1$, then $\chi_b\in\{1,\chi_\ell,\chi_{-r},\chi_D\}$. At $\ell$, $\chi_{-r}=\nu$; at $r$, $\chi_\ell=\nu$, as $(\ell/r)=(r/\ell)=-1$. By \cref{lem:stabilizer}(a), $\psi_r=a^{\pm1}\oplus b^{\pm1}\oplus1\oplus\chi_D$ with $a,b$ unramified, so $\chi_{a,r}$ is unramified or equal to $\chi_D$.
\begin{itemize}
\item $\chi_b=\chi_\ell$, $\chi_a=\chi_{-r}$: then $\chi_{a,r}$ is ramified and differs from $\chi_D$ by $\chi_\ell$, which is impossible.
\item $\chi_b=\chi_D$, $\chi_a=1$: then $\sigma_\ell(-I)=-1$, and $\Pi_r=\chi_D\otimes(a^{\pm1}\oplus b^{\pm1}\oplus\chi_D)$ has Frobenius $+1$ on its inertia-fixed line, so $\sigma_r(-I)=1$ by \cref{lem:lift}(c).
\item $\chi_b=\chi_{-r}$, $\chi_a=\chi_\ell$: then $\sigma_\ell(-I)=1$, $\nu=\chi_{a,r}$ is one of $a^{\pm1},b^{\pm1}$, say $a=\nu$, and $\Pi_r=\chi_{-r}\otimes(\nu\oplus b^{\pm1}\oplus1\oplus\chi_D)$ has the inertia-fixed line $\chi_{-r}\chi_D=\nu$, so $\sigma_r(-I)=-1$.
\end{itemize}
The first case is impossible, and in the other two, as for $\chi_b=\chi_{-\ell}$ when $r=1$, the product of signs is $-1$. So $\chi_b=1$ and $\chi_a=\chi_D$; then $\Pi_\ell=D_\vartheta\oplus\nu$, $\Pi_r=a^{\pm1}\oplus b^{\pm1}\oplus1$ is unramified if $r>1$, and $\Pi\in\mathcal S_\vartheta$.

\emph{Each $\Pi\in\mathcal S_\vartheta$ contributes once.} The parameter $\psi=\chi_D\boxplus\Pi$ is discrete for $G'$, with $m_\psi=1$ and centralizer $\{\pm1\}$, the center of $\SO_6(\C)$, so the condition on characters in (9) is empty and every product of local members occurs \cite[\S2.4, Thm.~4.0.1]{Taibi}. At $\ell$ the packet of $\psi_\ell=D_\vartheta\oplus\nu\oplus\chi_D$ contains exactly one of $\pi'_\pm$, once (\cref{lem:local6}(c)). It is $\pi'_+$: otherwise the automorphic representation with components $\pi'_-$ at $\ell$, the trivial representation at $\infty$ and at every other prime $q$ the member with $K'_q$-fixed vectors, given below, would have $-I_6\in G'(\Q)$ acting by $-1$, since $-I_6$ lies in every $K'_q$. At $p\nmid\ell r$ the packet has one unramified member, with a line of $K'_p$-fixed vectors \cite[\S6.4, Proposition]{Moeglin09}; at $r>1$ the same holds for $K'_r$ by \cref{lem:stabilizer}(b), the packet being the $L$-packet of $\psi_r$ \cite[(3.7)]{HLL}. So $\psi$ contributes exactly $\lambda_p(\Pi)$.
\end{proof}

\subsection{Descent and return}\label{ssec:return}
Here $\mathrm{pr}\colon\GSp_4\to\SO_5$ on dual groups, and for an eigenform of $M_\theta$ its parameter is the representation $\mu$ of \cref{prop:general}.

\begin{proposition}\label{prop:descent}
For each $\Pi\in\mathcal S_\vartheta$ there is exactly one eigensystem of $M_\theta$ whose parameter $\mu$ satisfies $\mathrm{pr}(\mu_p)=\Pi_p$ for almost all $p$, and then $\mathrm{pr}(\mu_p)=\Pi_p$ for all $p\ne\ell$. Every eigensystem of $M_\theta$ arises in this way from exactly one $\Pi\in\mathcal S_\vartheta$.
\end{proposition}

\begin{proof}
\emph{Uniqueness.} Let $\mu,\mu'$ be parameters of eigenforms of $M_\theta$ with $\mathrm{pr}(\mu_p)=\mathrm{pr}(\mu'_p)$ for almost all $p$. Their Galois representations $\rho,\rho'$ of \cref{prop:general}(c) are irreducible, already on $W_{\Q_\ell}$. The roots of \eqref{eq:Hp} are stable under $\alpha\mapsto p^3/\alpha$, so by Chebotarev's theorem and the Brauer--Nesbitt theorem $\rho$ is isomorphic to its dual twisted by the inverse cube of the cyclotomic character. By Schur's lemma the invariant pairing this gives is unique up to a scalar, hence symmetric or alternating, and it is alternating as $\rho|_{W_{\Q_\ell}}$ is irreducible and symplectic up to twist. The same holds for $\rho'$. So $\mathrm{pr}\circ\rho$ and $\mathrm{pr}\circ\rho'$ are orthogonal representations of dimension~$5$, and they are semisimple: the Zariski closure $H$ of $\rho(G_\Q)$ is reductive, as the vectors fixed by the unipotent radical of $H^\circ$ form a nonzero $H$-stable subspace, hence everything, $\rho$ being irreducible, and in characteristic zero the representations of $H$ are semisimple; the same holds for $\rho'$. They have the same characteristic polynomials at almost all Frobenius elements, hence are isomorphic by Chebotarev's theorem and the Brauer--Nesbitt theorem, and conjugate under $\SO_5$, as on each isotypic component the invariant symmetric forms are equivalent and $\Orth_5=\SO_5\times\{\pm1\}$. Lifting the conjugating element to $\GSp_4$ gives $\rho'\cong\rho\otimes\beta$ with a character $\beta$, and $\beta^2=1$ as the multipliers agree. Then $\mu'\cong\mu\otimes\beta$, the two agreeing at almost all places \cite[Thm.~4.8]{JacquetShalika}. As $\mu_p$ and $\mu'_p$ are unramified at $p\ne\ell$, so is $\beta$; so $\beta$ is trivial or the quadratic character of conductor $\ell$, and the latter would make the inertia characters of $\mu'_\ell$ of even order, against $\mu'_\ell\leftrightarrow\varphi_\theta$. So $\mu'=\mu$.

\emph{Descent.} Let $\Pi\in\mathcal S_\vartheta$, and let $\sigma$ be the discrete automorphic representation of $\Sp_4$ of the proof of \cref{prop:taibi}, unramified at every $p\ne\ell$. As there, $\prod_v\sigma_v(-I)=1$, and now $\sigma_v(-I)=1$ at every $v\ne\ell$ by \cref{lem:lift}, so $\sigma_\ell(-I)=1$, as also follows from \cref{lem:lift}(b). Following Gee and Taïbi's proof of their Theorem~8.1.2, let $\tilde\sigma$ be a discrete automorphic representation of $\GSp_4=\mathrm{GSpin}_5$ whose restriction to $\Sp_4$ contains $\sigma$, by Hiraga and Saito's theorem \cite[Thm.~5.1.2]{GeeTaibi}. Its central character $\omega$ has $\omega_p(-1)=\sigma_p(-I)=1$ at every prime $p$, so its restriction to $\widehat\Z^\times$ is a square, and $\omega=\beta^2$ for a Hecke character $\beta$; by \cite[Main Thm.~(iv)]{GanTakeda} we replace $\tilde\sigma$ by $\tilde\sigma\otimes\beta^{-1}\circ\mathrm{sim}$, of trivial central character. By \cite[Thm.~7.4.1]{GeeTaibi} $\tilde\sigma$ has a parameter $\mu'$ of one of the types of \cite[Remark~6.1.8]{GeeTaibi}, and comparing Satake parameters at unramified places through \cite[(5.1.3)]{GeeTaibi} gives $1\boxplus\Pi=\wedge^2\mu'$ there. As $\Pi$ is cuspidal of dimension~$5$, none of the types (b) to (f) is possible, exactly as in \cite[proof of Thm.~8.1.2]{GeeTaibi}, so $\mu'$ is a cuspidal symplectic representation of $\GL_4(\A_\Q)$ with trivial central character. At every prime $v$, $\tilde\sigma_v$ lies in the packet of $\mu'_v$, its $L$-parameter is $\mu'_v$ \cite[\S8.1]{GeeTaibi}, and $\mathrm{pr}(\mu'_v)=\Pi_v$ \cite[Thm.~8.1.2]{GeeTaibi}.

At $p\ne\ell$, $\Pi_p$ is unramified, so inertia acts on $\mu'_p$ through the kernel $\{\pm1\}$ of the restriction of $\mathrm{pr}$ to $\Sp_4(\C)$, by a quadratic character $\gamma_p$ of $\Z_p^\times$. At $\ell$, the proof of \cref{lem:lift}(b), with $\chi=1$, shows that the inertia characters of $\mu'_\ell$ are $x_0^{\pm1},y_0^{\pm1}$ of odd order times a common character $\gamma_\ell$ of order at most two, where $x_0y_0$, $x_0/y_0$ and their inverses are $\tilde\vartheta^{\pm1},\tilde\vartheta^{\pm\ell}$; as squaring is bijective on characters of odd order and $\tilde\theta^{(1+\ell)(1-\ell)}=\tilde\theta^2$, the $x_0^{\pm1},y_0^{\pm1}$ are $\tilde\theta^{\pm1},\tilde\theta^{\pm\ell}$. Let $\gamma$ be the quadratic Hecke character which is $\gamma_p$ on $\Z_p^\times$ for every prime $p$, and put $\mu=\mu'\otimes\gamma$. Then $\mu$ is cuspidal, symplectic, with trivial central character, unramified at every $p\ne\ell$, with $\mathrm{pr}(\mu_v)=\Pi_v$; at $\ell$ it is irreducible, without monodromy as the differential of the restriction of $\mathrm{pr}$ to $\Sp_4(\C)$ is injective, symplectic and tame with inertia characters $\tilde\theta^{\pm1},\tilde\theta^{\pm\ell}$, so $\mu_\ell\cong\varphi_\theta$, the symplectic form fixing $F^4=-1$ as in (b) of \cref{lem:local6}. Its infinitesimal character at $\infty$ is $(\tfrac32,\tfrac12,-\tfrac12,-\tfrac32)$, the one whose image under $\mathrm{pr}$ is $(2,1,0,-1,-2)$. By \cref{prop:general}(b), $\mu$ is the parameter of exactly one eigensystem of $M_\theta$.

\emph{Return.} Let $\mu$ be the parameter of an eigensystem of $M_\theta$. By \cite[Thm.~7.4.1]{GeeTaibi} there is a discrete automorphic representation $\tilde\sigma$ of $\GSp_4$ with parameter $\mu$, and it has a discrete automorphic restriction $\sigma$ to $\Sp_4$ \cite[\S5.1]{GeeTaibi}. As above, the parameter of $\sigma_v$ is $\mathrm{pr}(\mu_v)$ at every prime $v$; it is unramified at $p\ne\ell$, and at $\ell$ it is $\wedge^2\varphi_\theta\ominus1=D_\vartheta\oplus\nu$ by the computation in \cref{lem:lift}(b). By Arthur's theorem for $\Sp_4$ \cite[Thm.~1.5.2]{Arthur}, $\sigma$, whose infinitesimal character at $\infty$ is $(2,1)$, has a global parameter, and the argument of \cref{prop:taibi} at $\ell$ shows that it has no Arthur $\mathrm{SL}_2$ and that a block contains $D_\vartheta$. A decomposition $4+1$ is impossible, the central character of the block of dimension~$4$ being quadratic, unramified outside $\ell$ and equal to $\nu$ at $\ell$. So it is a cuspidal $\Pi$ of dimension~$5$, self-dual with $\omega_\Pi=1$, and $\Pi\in\mathcal S_\vartheta$, its component at $\infty$ being $\mathcal I_4\oplus\mathcal I_2\oplus1$: $\Pi$ is cuspidal and algebraic, of infinitesimal character $(2,1,0,-1,-2)$ and trivial central character, so $\Pi_\infty$ is tempered by Clozel's purity lemma \cite[Lemma~4.9]{Clozel}, hence $\mathcal I_4\oplus\mathcal I_2\oplus\eta$ with $\eta\in\{1,\mathrm{sgn}\}$, and $\eta=\det\Pi_\infty=1$. The eigensystem attached to $\Pi$ by the descent is the given one, by uniqueness, and $\Pi$ is determined by $\mu$ \cite[Thm.~4.8]{JacquetShalika}.
\end{proof}

\subsection{Satake on the six-dimensional space}\label{ssec:satake6}
\begin{lemma}\label{lem:satake6}
Let $p\nmid2\ell r$, and let $\pi_p$ be an irreducible representation of $G'(\Q_p)$ with $K'_p$-fixed vectors and $L$-parameter $\psi_p$. Then $T'_1(p)$ acts on $\pi_p^{K'_p}$ by $p^2\tr\psi_p(\Frob_p)$.
\end{lemma}

\begin{proof}
This is \cite[Lemma~4.7]{ChenevierStats} with $\dim V=6$, $T'_1(p)$ being the $p$-neighbor operator and the class $c(\chi)$ there that of $\psi_p(\Frob_p)$ in $\Orth_6(\C)$.
\end{proof}

For $\Pi\in\mathcal S_\vartheta$ attached to the parameter $\mu$ of an eigenform of $M_\theta$ with eigenvalue $T_2(p)$, \cref{lem:satake6} and \eqref{eq:satake5} give, with $s_p$ the Satake parameter of $\mu_p$ and $\Pi_p=\wedge^2s_p\ominus1$,
\begin{equation}\label{eq:lambda}
\lambda_p(\Pi)=p^2\chi_D(p)+p^2\bigl(\tr\wedge^2_0s_p\bigr)=p^2\chi_D(p)+T_2(p)+1 .
\end{equation}

\subsection{Proof of \texorpdfstring{\cref{thm:parity}}{the parity theorem}}\label{ssec:proofparity}
Let $\mathcal O$ be as in \cref{prop:count}, large enough to contain all the eigenvalues involved, and $p\nmid2\ell r$. By \cref{ssec:hecke}, the reduction of $\tr(T_1(p)\mid M_\vartheta)$ is $\sum_\kappa h_\vartheta(\kappa)a_p(\kappa)$, and that of $\tr(T_2(p)\mid M_\theta)$ is $\sum_\lambda h_\theta(\lambda)b_p(\lambda)$, the sums running over the mod~$2$ eigensystems $\kappa$ with $h_\vartheta(\kappa)\ne0$ and $\lambda$ with $h_\theta(\lambda)\ne0$. By \cref{prop:count,prop:taibi,prop:descent} and \eqref{eq:lambda}, in which $p^2\chi_D(p)+1$ is even,
\[
\sum_\kappa h_\vartheta(\kappa)\tr\rhobar_\kappa(\Frob_p)=\sum_\lambda h_\theta(\lambda)\tr(E\circ\rhobar_\lambda)(\Frob_p)\qquad\text{in }\Fbar,
\]
using \cref{lem:residual}(b) on the right. All these representations factor through a finite quotient $\Gamma$ of $G_\Q$, in which the Frobenius elements at $p\nmid2\ell r$ meet every conjugacy class, so this is an identity of functions on $\Gamma$. The $\rhobar_\kappa$ with $h_\vartheta(\kappa)\ne0$ are absolutely irreducible and pairwise non-isomorphic, and so are the $E\circ\rhobar_\lambda$ with $h_\theta(\lambda)\ne0$ (\cref{lem:residual}); $E\circ\rhobar_\lambda\cong\rhobar_\kappa$ exactly when $\kappa=E\lambda$, and $\lambda\mapsto E\lambda$ is injective, as $a_p$ is determined by $a_p^2$. Comparing coefficients by \cref{lem:traces} gives $h_\vartheta(E\lambda)\equiv h_\theta(\lambda)\pmod2$ for every $\lambda$. \qed

\section{The group \texorpdfstring{$\mathrm{Sz}(32)$}{Sz(32)}}\label{sec:sz32}

This section proves \cref{thm:sz32}.

\subsection{A lattice with an automorphism of order five}\label{ssec:L0}
Let $\ell\ge7$ be a prime with $\ell\equiv\pm2\pmod5$, that is, with $5\mid\ell^2+1$. Let $A_4=\{x\in\Z^5:\sum_ix_i=0\}$, whose dual quotient $A_4^\sharp/A_4$ is cyclic of order~$5$, generated by the class of $y=e_1-\frac15\sum_ie_i$, of norm $\frac45$. As for $A_6$ in the proof of \cref{lem:fixed}, the isometries of $A_4$ are the maps $\pm\pi$ with $\pi$ a permutation of the coordinates, and a permutation acts trivially on $A_4^\sharp/A_4$, as $\pi(y)-y\in A_4$. Choose $c\in\Z$ with $2c^2+\ell\equiv0\pmod5$, which exists as $\ell\equiv\pm2\pmod5$, let $v$ be a vector of norm $10\ell$ orthogonal to $A_4$, and put
\[
L_0=A_4\oplus\Z v+\Z\,(cy+\tfrac15v).
\]
The vector $cy+\frac15v$ has norm $\frac45c^2+\frac{10\ell}{25}=\frac25(2c^2+\ell)\in2\Z$ and integral products with $A_4$ and $v$, so $L_0$ is an even positive definite lattice of rank~$5$ and determinant $5\cdot10\ell/5^2=2\ell$. It lies in the genus of $L$, as all such lattices do \cite[\S7.1]{ChenevierTaibi}.

\begin{lemma}\label{lem:L0}
\begin{enumerate}
\item The group $\SO(L_0)$ is isomorphic to the symmetric group $S_5$, and it has $24$ elements of order~$5$.
\item If $L'$ is an even positive definite lattice of rank~$5$ and determinant $2\ell$ and $\SO(L')$ has an element of order~$5$, then $L'\cong L_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A vector $x\in L_0$ outside $A_4\oplus\Z v$ has a component $(\frac j5+m)v$ along $v$ with $5\nmid j$, of norm at least $10\ell/25>2$, and a vector of $A_4\oplus\Z v$ with a nonzero component along $v$ has norm at least $10\ell$. So the vectors of norm~$2$ of $L_0$ are the roots of $A_4$, and every isometry of $L_0$ preserves $A_4$ and $\Z v$. It is therefore $(\varepsilon\pi,\eta)$, acting by $\varepsilon\pi$ on $A_4$ and by $\eta$ on $v$, with $\varepsilon,\eta=\pm1$ and $\pi\in S_5$, and it preserves $L_0$ exactly when it maps $cy+\frac15v$ into $L_0$, that is, when $\varepsilon\equiv\eta\pmod5$. On $A_4\otimes\Q$, $\pi$ has determinant $\mathrm{sgn}(\pi)$, so $(\varepsilon\pi,\varepsilon)$ has determinant $\mathrm{sgn}(\pi)\varepsilon$, and $\pi\mapsto(\mathrm{sgn}(\pi)\pi,\mathrm{sgn}(\pi))$ is an isomorphism $S_5\to\SO(L_0)$. Its elements of order~$5$ are the images of the $24$ five-cycles.

(b) Let $\gamma\in\SO(L')$ have order~$5$. Its characteristic polynomial is $(X-1)\Phi_5(X)$, with $\Phi_5$ the cyclotomic polynomial. Put $L'_1=L'\cap\ker(\gamma-1)$ and $L'_4=L'\cap\ker\Phi_5(\gamma)$, orthogonal of ranks $1$ and~$4$. Write $\Phi_5(X)=5+(X-1)R(X)$ with $R\in\Z[X]$. For $x\in L'$, $\Phi_5(\gamma)x\in L'_1$ and $(\gamma-1)R(\gamma)x\in L'_4$, so $5L'\subset L'_1\oplus L'_4$. The projection to $L'_1\otimes\Q$ maps $L'$ into $L'^\sharp_1\cap\frac15L'_1$ with kernel $L'_4$, so $L'/(L'_1\oplus L'_4)$ embeds in $L'^\sharp_1/L'_1$ and is killed by~$5$; its order is $5^e$ with $e\le1$, and $\det L'_1\cdot\det L'_4=2\ell\cdot5^{2e}$. The action of $\gamma$ makes $L'^\sharp_4/L'_4$ a module over $\Z[X]/(\Phi_5)=\Z[\zeta_5]$. For $p=2$ and $p=\ell$, which have order four modulo~$5$, $\Z[\zeta_5]\otimes\Z_p$ is a discrete valuation ring with residue field $\F_{p^4}$, so the $p$-part of $\det L'_4$ is a power of $p^4$ dividing $p$, hence~$1$. So $\det L'_4=5^j$. As no even positive definite unimodular lattice has rank~$4$ \cite[\S I.1]{ChenevierLannes}, $j\ge1$, and $j\le2e\le2$ as $\det L'_1$ is an integer. If $j=2$, then $\det L'_1=2\ell$ is prime to $5$, against the embedding of the quotient of order $5$ in $L'^\sharp_1/L'_1$. So $j=e=1$, $L'_1=\Z v'$ with $(v',v')=10\ell$, and $L'_4\cong A_4$, the only even positive definite lattice of rank~$4$ and determinant~$5$ \cite[Table~1.2]{ChenevierTaibi}. Identifying $L'_4$ with $A_4$, $L'$ is generated over $A_4\oplus\Z v'$ by a vector $c'y+\alpha+\frac15v'$ with $\alpha\in A_4$, and $5\nmid c'$ as $L'\cap\Q v'=\Z v'$. Its norm is $\frac25(2c'^2+\ell)$ modulo $2\Z$; as $L'$ is even, $c'\equiv\pm c\pmod5$, and replacing $v'$ by $-v'$ if needed gives $L'\cong L_0$.
\end{proof}

\begin{lemma}\label{lem:dimension}
Let $\ell\ge7$ be a prime with $\ell\equiv\pm2\pmod5$, and let $\theta$ be a character of $T$ whose order is divisible by the largest power of $5$ dividing $\ell^2+1$. Then
\[
\dim M_\theta=\frac{4k^2+1}5,\qquad k=\frac{\ell^2-1}{48}.
\]
If moreover $\ell\equiv\pm1\pmod8$, then $k$ is an integer and $\dim M_\theta$ is odd.
\end{lemma}

\begin{proof}
Let $L_i$, $i\in I$, represent the classes of the genus of $L$, and $\Gamma_i=\SO(L_i)$. By the description of $X_\ell$ in \cref{ssec:M}, $X_\ell$ is the disjoint union of the sets $\Gamma_i\backslash\mathrm{Isom}(\overline L,\overline L_i)$, on which $\Orth(\overline L)$ acts on the right, and $\Gamma_i$ embeds in $\Orth(\overline L_i)\cong\Orth_4^-(\F_\ell)$ by \cref{lem:fixed}(a). Let $\chi_\theta$ be the character of $\tau_\theta$, which is real. By Frobenius reciprocity,
\[
\dim M_\theta=\sum_{i\in I}\frac1{|\Gamma_i|}\sum_{\gamma\in\Gamma_i}\chi_\theta(\bar\gamma),
\]
with $\bar\gamma$ the image of $\gamma$. We evaluate the terms.

\emph{The identity.} The terms with $\gamma=1$ give $2(\ell^2-1)\sum_i|\Gamma_i|^{-1}$. The lattice $L\otimes\Z_\ell=U\perp\langle\ell\varepsilon\rangle$ is maximal, so its stabilizer $K_\ell$ is the normalizer of a maximal parahoric subgroup \cite[\S4]{BelolipetskyGan}, and $K_\ell/K_\ell^1=\Orth(U/\ell U)\cong\Orth_4^-(\F_\ell)$ (\cref{ssec:types}) has order $2\ell^2(\ell^4-1)$ and two positive roots. At $p\ne\ell$, $G$ is split and $K_p$ is hyperspecial. The mass formula in the form of \cite[Thm.~3.1]{BelolipetskyGan} then gives
\[
\sum_i\frac1{|\Gamma_i|}=2\cdot\frac{1!\,3!}{(2\pi)^6}\cdot\zeta(2)\zeta(4)\cdot\lambda_\ell,\qquad\lambda_\ell=\frac{\ell^{-4}|\SO_5(\F_\ell)|}{\ell^{-2}|\Orth_4^-(\F_\ell)|}=\frac{(\ell^2-1)(\ell^4-1)}{2(\ell^4-1)},
\]
that is $\frac1{2880}\cdot\frac{\ell^2-1}2=\frac{\ell^2-1}{5760}$, as $\zeta(2)\zeta(4)=\pi^6/540$. So the identity contributes $(\ell^2-1)^2/2880=4k^2/5$.

\emph{Other elements.} Let $\gamma\ne1$ with $\chi_\theta(\bar\gamma)\ne0$. As $\gamma$ has finite order prime to $\ell$, $\bar\gamma$ is semisimple. As $\tau_\theta$ is induced from $\SO_4^-(\F_\ell)$, and by the character formula of Deligne and Lusztig \cite[proof of Lemma~8.3]{Geck}, $\bar\gamma$ is conjugate to an element $t\ne1$ of $T$; let $m$ be its order, which divides $\ell^2+1$. If $m>2$, the eigenvalues $t^{\pm1},t^{\pm\ell}$ of $\bar\gamma$ on $\overline L_i$ are four distinct primitive $m$-th roots of unity, so the cyclotomic polynomial $\Phi_m$ divides the characteristic polynomial of $\gamma$, $4\le\varphi(m)\le5$, and $\varphi(m)=4$. As $\ell^2+1\equiv2\pmod4$ and $3\nmid\ell^2+1$, $m$ is $5$ or $10$. If $m=10$ or $m=2$, a power of $\gamma$ is an element of $\Gamma_i$ acting on $\overline L_i$ by $-1$; there is none, as $-1\in\Orth(\overline L)$ fixes no point of $X_\ell$ (\cref{lem:fixed}(b),(c)). So $\gamma$ has order~$5$, and by \cref{lem:L0} this happens only for the class of $L_0$, whose $24$ elements of order~$5$ all qualify: as $|\Orth_4^-(\F_\ell)|=2\ell^2(\ell^2-1)(\ell^2+1)$ and $5\nmid\ell^2-1$, the Sylow $5$-subgroup of $T$ is one of $\Orth_4^-(\F_\ell)$, and every element of order~$5$ is conjugate into~$T$. For $t\in T$ with $t^2\ne1$, $t$ is regular with centralizer $T$ in $\SO_4^-$, and the character formula gives $R_T^\theta(t)=\theta(t)+\theta(t)^{-1}$, the rational Weyl group of $T$ having order two (\cref{ssec:types}); so
\[
\chi_\theta(t)=-\bigl(\theta(t)+\theta(t)^\ell+\theta(t)^{-1}+\theta(t)^{-\ell}\bigr).
\]
If $t$ has order~$5$, $\theta(t)$ is a primitive fifth root of unity, as $\theta$ is injective on the Sylow $5$-subgroup of $T$, and as $\ell$ has order four modulo~$5$ the four terms are the four primitive fifth roots of unity; so $\chi_\theta(t)=1$. The elements of order~$5$ contribute $24/|\SO(L_0)|=\frac15$.

Together, $\dim M_\theta=(4k^2+1)/5$. If $\ell\equiv\pm1\pmod8$, then $16$ and $3$ divide $\ell^2-1$, so $k$ is an integer, and $4k^2+1$ is odd.
\end{proof}

\subsection{Conjugate types}\label{ssec:conjugate}
For a mod~$2$ eigensystem $\lambda=(a_p,b_p)_p$ we put $F\lambda=(a_p^2,b_p^2)_p$. On eigensystems $E^2=F$, and $E$ and $F$ commute.

\begin{lemma}\label{lem:conjugate}
Let $\theta\ne1$ be a character of $T$ of odd order and $\sigma$ an automorphism of $\Qbar$.
\begin{enumerate}
\item $\sigma\circ\theta$ is a character of $T$, and $\sigma$ carries the eigensystems of $M_\theta$, with their multiplicities, to those of $M_{\sigma\circ\theta}$, applying $\sigma$ to the eigenvalues.
\item If $\sigma$ preserves the valuation of $\Qbar$ defined by the embedding $\Qbar\to\overline\Q_2$ and induces $x\mapsto x^2$ on its residue field, then $\sigma\circ\theta=\theta^2$ and $h_{\theta^2}(F\lambda)=h_\theta(\lambda)$ for every mod~$2$ eigensystem $\lambda$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The character formula \cite[proof of Lemma~8.3]{Geck} expresses $R_T^\theta$ through the values of $\theta$ and Green functions, which take integer values \cite[Remark~2.9]{Geck}; so $\sigma\circ R_T^\theta=R_T^{\sigma\circ\theta}$, and $\sigma\circ\chi_\theta=\chi_{\sigma\circ\theta}$. The action of $\Orth_4^-(\F_\ell)$ on $\Q[X_\ell]$ and the operators $T_1(p),T_2(p)$ are defined over $\Q$, so applying $\sigma$ to the values of functions on $X_\ell$ is a $\sigma$-linear bijection of $\Qbar[X_\ell]$ commuting with them. It carries the $\tau_\theta$-isotypic part, the image of the idempotent attached to $\chi_\theta$, to the $\tau_{\sigma\circ\theta}$-isotypic part, and an eigenspace with eigenvalues $(c_p,c'_p)$ to one with eigenvalues $(\sigma(c_p),\sigma(c'_p))$. As $M_\theta\cong\mathrm{Hom}(\tau_\theta,\Qbar[X_\ell])$ as Hecke modules, this is~(a).

(b) Such a $\sigma$ preserves the valuation ring and its maximal ideal. For a root of unity $\zeta$ of odd order, $\sigma(\zeta)$ and $\zeta^2$ have the same order and the same reduction, so they are equal; hence $\sigma\circ\theta=\theta^2$. By (a), the eigensystems of $M_{\theta^2}$ are the $\sigma$-images of those of $M_\theta$, with the same multiplicities, and the reduction of $\sigma(c)$ is the square of that of $c$.
\end{proof}

Such a $\sigma$ exists, as the decomposition group of the valuation maps onto the Galois group of its residue field over $\F_2$. In particular $F$ maps $X_\theta$ bijectively onto $X_{\theta^2}$.

\subsection{Proof of \texorpdfstring{\cref{thm:sz32}}{Theorem 1.1}}\label{ssec:proofsz32}
Let $\ell=7$, so that $T$ is cyclic of order $50$, and let $\theta$ be a character of $T$ of order $25$. Then $\theta^{1+\ell}=\theta^8$, and $\theta$, $\theta^8$ have order $25$. The genus of $L$ has one class \cite[Table~1.3]{ChenevierTaibi}, which is $L_0$, with $\SO(L_0)\cong S_5$ (\cref{lem:L0}). In the proof of \cref{lem:dimension} only the identity and the $24$ elements of order~$5$ contribute, so $\dim M_\theta=\dim M_{\theta^8}=(96+24)/120=1$. Let $\lambda$ be the mod~$2$ eigensystem of the eigenform of $M_\theta$; then $X_\theta=\{\lambda\}$, and $X_{\theta^8}$ has one element.

The eigenvalues of $M_\theta$ lie in the quintic subfield $K$ of $\Q(\zeta_{25})$: an automorphism $\sigma$ of $\Qbar$ fixing $K$ acts on $\Q(\zeta_{25})$ as $\zeta\mapsto\zeta^{7^i}$, so $\sigma\circ\theta=\theta^{7^i}$ and $M_{\sigma\circ\theta}=M_\theta$, and by \cref{lem:conjugate}(a) $\sigma$ fixes the eigenvalues. The prime $2$ is inert in $K$, as $2$ generates $(\Z/25\Z)^\times$, and the residue field is $\F_{32}$. By \cref{thm:parity}, $h_{\theta^8}(E\lambda)$ is odd, so $E\lambda\in X_{\theta^8}$. By \cref{lem:conjugate}(b), applied three times, $F^3\lambda\in X_{\theta^8}$; that is, $M_{\theta^8}$ is the conjugate of $M_\theta$ by an automorphism of $\Qbar$ inducing $\zeta\mapsto\zeta^8$ on $\Q(\zeta_{25})$ and $x\mapsto x^8$ on $\F_{32}$. Hence
\[
E\lambda=F^3\lambda,\qquad\text{that is}\qquad b_p=a_p^8\ \text{and}\ a_p^2=b_p^8\quad(p\nmid14).
\]
Let $\rhobar=\rhobar_\lambda$, absolutely irreducible with values in $\Sp_4(\Fbar)$, unramified outside $14$, with $\rhobar(I_7)$ cyclic of order $25$ (\cref{lem:residual}(a)). By \cref{lem:residual}(b), $E\circ\rhobar$ is absolutely irreducible with characteristic polynomial $X^4+b_pX^3+a_p^2X^2+b_pX+1$ at $\Frob_p$, which is that of $F^3\circ\rhobar$. By Chebotarev's theorem and the Brauer--Nesbitt theorem, $E\circ\rhobar\cong F^3\circ\rhobar$. As $a_p,b_p\in\F_{32}$, $F^5\lambda=\lambda$, and $E^5\lambda=E^4F^3\lambda=F^5\lambda=\lambda$; so $E^5\circ\rhobar$, which is absolutely irreducible by \cref{lem:residual}(b), has the characteristic polynomials of $\rhobar$, and $E^5\circ\rhobar\cong\rhobar$. So $5$ is an $E$-period of $\rhobar$, and the least one divides $5$ (\cref{ssec:descent}). It is not $1$, since inertia at $7$ acts on $E\circ\rhobar$ by $\bar\theta^{\pm8},\bar\theta^{\pm56}$ and on $\rhobar$ by $\bar\theta^{\pm1},\bar\theta^{\pm7}$, and $8\not\equiv\pm1,\pm7\pmod{25}$.

By \cref{lem:lang}(b), $\rhobar$ is conjugate to a representation with values in $\Sz(32)$, with least $E$-period $5$. We apply \cref{prop:image} with $d=25$: $d$ is odd, prime to $7$, does not divide $31$, $7\not\equiv\pm1\pmod{25}$, and $7\equiv-1\pmod8$, which is \ref{im:quartic}. So $\rhobar(G_\Q)=\Sz(32)$, and the field cut out by $\rhobar$ is a Galois extension of $\Q$ with group $\Sz(32)$, unramified outside $\{2,7\}$. \qed

\begin{remark}\label{rem:sz32}
We find that $a_p$ is a root of $Y^5+Y^3+1$, $Y^5+Y^2+1$, $Y^5+Y^2+1$ and $Y^5+Y^3+Y^2+Y+1$ for $p=3,5,11,13$, and that $\rhobar(\Frob_p)$ has order $31$, $25$, $25$ and $41$ \cite{Record}.
\end{remark}

\section{Infinitely many Suzuki groups}\label{sec:infinite}

This section proves \cref{thm:family,thm:table}, through \cref{prop:image}, \cref{prop:cycles} below and the argument of \cref{ssec:proofsz32}.

\subsection{Odd cycles}\label{ssec:cycles}
\begin{proposition}\label{prop:cycles}
Let $\ell\ge7$ be a prime, $\theta\ne1$ a character of $T$ of odd order $d$, and $N$ the order of $1+\ell$ in $(\Z/d\Z)^\times/\langle\ell\rangle$.
\begin{enumerate}
\item $E^N$ permutes $X_\theta$.
\item Suppose that $N$ is odd, and let $\lambda\in X_\theta$ lie on a cycle of $E^N$ of odd length $s$. Then $n=Ns$ is the least $E$-period of $\rhobar_\lambda$, and $\rhobar_\lambda$ is conjugate to a representation $\rhobar\colon G_\Q\to\Sz(2^n)$, unramified outside $2\ell$, with $\rhobar(I_\ell)$ cyclic of order $d$.
\item If moreover $d\nmid2^n-1$ and $\rhobar$ satisfies condition \ref{im:quartic} or \ref{im:trace} of \cref{prop:image}, then $n>1$ and $\Sz(2^n)$ is the Galois group of a Galois extension of $\Q$ unramified outside $\{2,\ell\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $\lambda\in X_\theta$. Applying \cref{thm:parity} $j$ times, $h_{\theta^{(1+\ell)^j}}(E^j\lambda)$ is odd. As $(1+\ell)^N\equiv\ell^i\pmod d$ for some $i$, and $M_{\theta^\ell}=M_\theta$, this gives $E^N\lambda\in X_\theta$. The map $E^N$ is injective, as $a_p$ is determined by $a_p^2$, and $X_\theta$ is finite.

(b) By \cref{lem:residual}, $\rhobar_\lambda$ is absolutely irreducible with values in $\Sp_4(\Fbar)$, unramified outside $2\ell$, and $\rhobar_\lambda(I_\ell)$ is cyclic of order $d$, acting by $\bar\theta^{\ell^i}$, $0\le i\le3$; and for $j\ge1$, $E^j\circ\rhobar_\lambda$ is absolutely irreducible, with characteristic polynomials at the $\Frob_p$ given by $E^j\lambda$ and inertia at $\ell$ acting by the characters $\bar\theta^{(1+\ell)^j\ell^i}$. By Chebotarev's theorem and the Brauer--Nesbitt theorem, $j$ is an $E$-period exactly when $E^j\lambda=\lambda$. Then also the inertia characters agree, so $(1+\ell)^j\in\langle\ell\rangle$ modulo $d$ and $N\mid j$, and $(E^N)^{j/N}\lambda=\lambda$ gives $s\mid j/N$. Conversely $E^{Ns}\lambda=\lambda$. So the least $E$-period is $n=Ns$, which is odd, and \cref{lem:lang}(b) conjugates $\rhobar_\lambda$ into $\Sz(2^n)$.

(c) The order $d>1$ is odd and divides $\ell^2+1$, so it is prime to $\ell$, and $\ell\not\equiv\pm1\pmod d$. So \cref{prop:image} applies, $n>1$ and $\rhobar(G_\Q)=\Sz(2^n)$, and the field cut out by $\rhobar$ is a Galois extension of $\Q$ with group $\Sz(2^n)$, unramified outside $\{2,\ell\}$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:family}}{Theorem 1.2}}\label{ssec:proofB}
\emph{Part \ref{fam:a}.} Let $\theta$ be a character of $T$ of order $d$, which is not trivial as $5\mid d$. As $\ell\equiv\pm1\pmod8$ and $\ell\equiv\pm2\pmod5$, $\ell\ge7$, and \cref{lem:dimension} shows that $\dim M_\theta$ is odd. As $\sum_\lambda h_\theta(\lambda)=\dim M_\theta$ (\cref{ssec:hecke}), $X_\theta$ has odd cardinality. By \cref{prop:cycles}(a), $E^N$ is a permutation of $X_\theta$, so it has a cycle of odd length $s$. Let $n=Ns$, which is odd. As $2$ has order $4$ modulo~$5$, $5\nmid2^n-1$, so $d\nmid2^n-1$, and condition \ref{im:quartic} holds as $\ell\equiv\pm1\pmod8$. By \cref{prop:cycles}(b),(c), $\Sz(2^n)$ is the Galois group of a Galois extension of $\Q$ unramified outside $\{2,\ell\}$.

\emph{Part \ref{fam:b}.} Let $\alpha=-1-i\in\Z[i]$, so that $|\alpha|^2=2$ and $\alpha\equiv1$ modulo $2+i$. For odd $n$ let $g_n=|\alpha^n-1|^2$ and $c_n=|\Phi_n(\alpha)|^2$, with $\Phi_n$ the cyclotomic polynomial, so that $g_n=\prod_{m\mid n}c_m$. As $2\operatorname{Re}\alpha^n=\pm2^{(n+1)/2}$ for odd $n$, $g_n=2^n+1-e_n2^{(n+1)/2}$ with $e_n=\pm1$, and $5\mid g_n$, as $2+i$ divides $\alpha^n-1$.

\begin{lemma}\label{lem:witness}
For each odd $n\ge7$ there is a prime $q\mid g_n$ modulo which $2$ has order~$4n$.
\end{lemma}

\begin{proof}
For odd $n>1$, $\Phi_{4n}(X)=\Phi_n(-X^2)$ and $\Phi_n(Y^2)=\Phi_n(Y)\Phi_n(-Y)$. As $\alpha^2=2i$, $\Phi_{4n}(2)=\Phi_n(2i)\Phi_n(-2i)=|\Phi_n(\alpha)\Phi_n(-\alpha)|^2$, so $c_n$ divides $\Phi_{4n}(2)$, which is odd. A prime $q$ divides $\Phi_{4n}(2)$ only if $4n=oq^j$ with $o$ the order of $2$ modulo~$q$; so $o=4n$ if $q\nmid n$. If $q\mid n$, then $o$ divides $q-1$ and every prime factor of $4n$ other than $q$ divides $o$, so $q$ is the largest prime factor $P(n)$ of $n$; and $q^2\nmid\Phi_{4n}(2)$, as $v_q(2^{oq^i}-1)=v_q(2^o-1)+i$ for $i\ge0$. So it is enough that $c_n>P(n)$. Now
\[
\log_2c_n=\sum_{m\mid n}\mu(n/m)\log_2|\alpha^m-1|^2=\varphi(n)+\sum_{m\mid n}\mu(n/m)\log_2|1-\alpha^{-m}|^2 .
\]
As $|1-\alpha^{-1}|^2=\frac52$, $|1-\alpha^{-3}|^2=\frac58$, $|1-\alpha^{-5}|^2=\frac{25}{32}$ and $|\alpha^{-m}|=2^{-m/2}$, the last sum has absolute value at most $\log_2\frac52+\log_2\frac85+\log_2\frac{32}{25}-2\sum_{m\ge7\text{ odd}}\log_2(1-2^{-m/2})<2.36+0.6<3$, the tail being at most $4u/\bigl((1-u)\ln2\bigr)<0.6$ for $u=2^{-7/2}$, by $-\ln(1-x)\le x/(1-x)$ and $\sum_{m\ge7\text{ odd}}2^{-m/2}=2u$. If $P(n)\ge7$, then $\varphi(n)\ge P(n)-1>3+\log_2P(n)$. Otherwise $n\ge9$ has no prime factors other than $3$ and $5$, and $\varphi(n)\ge6>3+\log_25$. In both cases $c_n>P(n)$.
\end{proof}

Let $t\ge1$ be odd, and let $n=t$ if $t\ge7$, and $n=7,9,15$ if $t=1,3,5$; so $n\ge7$ is an odd multiple of $t$. Let $q$ be as in \cref{lem:witness}; then $q>4n$, so $q\ne5$. As $2^{2n}\equiv-1$ modulo $q$ and modulo~$5$, $x=2^n$ satisfies $x^2\equiv-1$ modulo $5q$, and as $5q\mid g_n$, $1+x\equiv e_n2^{(n+1)/2}$ modulo $5q$. Of the five classes modulo $25$ that reduce to $x$ modulo~$5$, one has square $-1$; by Dirichlet's theorem there is a prime $\ell\equiv7\pmod8$ with $\ell\equiv x\pmod{5q}$ in one of the other four classes modulo~$25$. Then $\ell\equiv\pm2\pmod5$, $5$ exactly divides $\ell^2+1$, and $d=5q$ is an odd divisor of $\ell^2+1$ divisible by the largest power of $5$ dividing $\ell^2+1$. Modulo $d$, $2$ has order $4n$, $\langle\ell\rangle=\langle2^n\rangle$ has order~$4$ and contains $-1$, and $1+\ell\equiv e_n2^{(n+1)/2}$. As $2^m\in\langle2^n\rangle$ exactly when $n\mid m$, and $(n+1)/2$ is prime to $n$, the image of $1+\ell$ in $(\Z/d\Z)^\times/\langle\ell\rangle$ has order $N=n$, which is odd. By \ref{fam:a} there is an odd $s$ such that $\Sz(2^{ns})$ is the Galois group of a Galois extension of $\Q$ unramified outside $\{2,\ell\}$, and $k=ns$ is an odd multiple of $t$. This proves \cref{thm:family}.

\subsection{Proof of \texorpdfstring{\cref{thm:table}}{Theorem 1.3}}\label{ssec:proofC}
For each prime $\ell$ of \cref{tab:pairs} we choose characters $\theta$ of $T$ and find cycles of odd length of $E^N$ on $X_\theta$, from the operators $T_1(p)$ and $T_2(p)$ at $p=3$ and $p=5$, through the two lemmas below. We find the classes of the genus of $L$ by $3$-neighbors and check them complete against the mass $(\ell^2-1)/5760$ of the proof of \cref{lem:dimension}. The representation $\tau_\theta$ factors through $H=\Orth_4^-(\F_\ell)/\{\pm1\}$, of order $\ell^2(\ell^4-1)$, and its degree $2(\ell^2-1)$ has the same $2$-part, so $\tau_\theta$ has $2$-defect zero: for a stable lattice $\tau^\circ\subset\tau_{\theta,\mathcal K}$, $\mathrm{Hom}_{\mathcal O[H]}(\tau^\circ,\mathcal O[X_\ell/\langle-1\rangle])$ is a Hecke-stable lattice in $M_\theta\otimes\mathcal K$ whose reduction is $\mathrm{Hom}_{\Bbbk[H]}(\tau^\circ\otimes\Bbbk,\Bbbk[X_\ell/\langle-1\rangle])$, with $\mathcal K$, $\mathcal O$ and $\Bbbk$ as in \cref{ssec:hecke}, and we compute on the latter. For $\ell=17$ and $23$ and $d=5$, the operator $C$ of \cref{lem:reading5}(b) is $T_1(3)$. For a finite set $S$ of primes not dividing $2\ell$, the restriction of a mod~$2$ eigensystem $\lambda$ to $S$ is $\lambda_S=(a_p,b_p)_{p\in S}$, and $E$ acts on restrictions by $(a_p,b_p)\mapsto(b_p,a_p^2)$.

\begin{lemma}\label{lem:reading}
Let $\ell\ge7$, $\theta\ne1$ of odd order and $N$ be as in \cref{prop:cycles}, and suppose that the reductions of the eigensystems of $M_\theta$, counted with multiplicity, have pairwise distinct restrictions to $S$. Then $X_\theta$ is the set of these reductions, $\lambda\mapsto\lambda_S$ is injective on $X_\theta$, and $E^N$ acts on $X_\theta$ as it acts on the restrictions.
\end{lemma}

\begin{proof}
As $h_\theta(\lambda)$ is the number of eigensystems of $M_\theta$, with multiplicity, that reduce to $\lambda$, it is at most one, and the first two assertions follow. For $\lambda\in X_\theta$, $E^N\lambda\in X_\theta$ by \cref{prop:cycles}(a), and its restriction to $S$ is the image of $\lambda_S$, which determines it.
\end{proof}

\begin{lemma}\label{lem:reading5}
Let $\ell\ge7$ be a prime with $\ell\equiv\pm2\pmod5$ and $\theta$ a character of $T$ of order~$5$. Then the $N$ of \cref{prop:cycles} is $1$, $F$ permutes $X_\theta$, and the characteristic polynomial of an integral linear combination $C$ of the operators $T_1(p),T_2(p)$ on $M_\theta$ has integer coefficients.
\begin{enumerate}
\item Let $p\nmid2\ell$, and let $f$ be an irreducible factor of odd degree $t$ of the reduction modulo~$2$ of the characteristic polynomial of $T_1(p)$, of multiplicity one, and suppose that $b_p(\lambda)=a_p(\lambda)^{2^{(t+1)/2}}$ whenever $h_\theta(\lambda)\ne0$ and $f(a_p(\lambda))=0$. Then the $\lambda\in X_\theta$ with $f(a_p(\lambda))=0$ form a cycle of $E$ of length~$t$.
\item Let $f$ be an irreducible factor of odd degree $t$ of the reduction modulo~$2$ of the characteristic polynomial of $C$, of multiplicity one, and suppose that the other irreducible factors, counted with multiplicity, have total degree less than $t$. Then the $\lambda\in X_\theta$ with $f(C(\lambda))=0$ form a cycle of $E$ of length $t$; here $C(\lambda)$ is the eigenvalue of $C$ on $\lambda$.
\end{enumerate}
\end{lemma}

\begin{proof}
As $\ell$ generates $(\Z/5\Z)^\times$, $N=1$ and every character of order $5$ of $T$ is of the form $\theta^{\ell^i}$, with $M_{\theta^{\ell^i}}=M_\theta$. By \cref{lem:conjugate}(a), every automorphism of $\Qbar$ permutes the eigensystems of $M_\theta$ with their multiplicities, so the characteristic polynomial of $C$ has rational, hence integer, coefficients; and by \cref{lem:conjugate}(b), $F$ maps $X_\theta$ onto $X_{\theta^2}=X_\theta$.

By \cref{ssec:hecke}, the sum of $h_\theta(\lambda)$ over the $\lambda$ with $a_p(\lambda)=x$ is the multiplicity of $x$ as a root of the reduced characteristic polynomial of $T_1(p)$, and likewise for $C$.

(a) For each root $x$ of $f$ there is exactly one $\lambda_x$ with $h_\theta(\lambda_x)\ne0$ and $a_p(\lambda_x)=x$, and $h_\theta(\lambda_x)=1$. Then $E\lambda_x\in X_\theta$, and $a_p(E\lambda_x)=b_p(\lambda_x)=x^{2^j}$ with $j=(t+1)/2$, again a root of $f$; so $E\lambda_x=\lambda_{x^{2^j}}$. As $2j\equiv1\pmod t$, $j$ is prime to $t$, and $x\mapsto x^{2^j}$ is a cycle of length $t$ on the roots of $f$.

(b) As in (a), the roots $x$ of $f$ give $t$ elements $\lambda_x$ of $X_\theta$ with $C(\lambda_x)=x$, and $F\lambda_x=\lambda_{x^2}$, as $C(F\lambda)=C(\lambda)^2$; so they form one orbit $O$ of $F$, and their values generate $\F_{2^t}$. Every other $\lambda\in X_\theta$ has $C(\lambda)$ a root of another factor, and if its values generated $\F_{2^t}$, its $t$ distinct images under the powers of $F$ would lie in $X_\theta$, outside $O$, each with $h_\theta\ge1$, against the degree bound. As $E\lambda=(b_p,a_p^2)$ and $E^2\lambda=F\lambda$ generate the same field as $\lambda$, and $E\lambda\in X_\theta$, $E$ maps $O$ to itself. It commutes with $F$, which acts on $O$ as a cycle $\pi$ of length $t$, so it acts on $O$ as a power $\pi^j$, and $E^2=F$ gives $2j\equiv1\pmod t$. So $E$ acts on $O$ as a cycle of length $t$.
\end{proof}

We now go through the primes $\ell$ of \cref{tab:pairs}. In each case $\theta$ has odd order $d\mid\ell^2+1$, $N$ is odd, and \cref{prop:cycles} gives $\Sz(2^n)$, unramified outside $\{2,\ell\}$, for $n=Ns$ with $s$ the length of a cycle of $E^N$ of odd length on $X_\theta$, once $d\nmid2^n-1$ and condition \ref{im:quartic} or \ref{im:trace} of \cref{prop:image} is checked. When $5\mid d$, $d\nmid2^n-1$ for every odd $n$, as $2$ has order $4$ modulo~$5$.

\emph{$\ell=17$.} Here $\ell\equiv1\pmod8$, $\ell\equiv2\pmod5$ and $\ell^2+1=2\cdot5\cdot29$, and condition~\ref{im:quartic} holds.
\begin{itemize}
\item $d=145$. Then $N=7$, as $18^7\equiv17\pmod{145}$ and $18\notin\langle17\rangle=\{\pm1,\pm17\}$, and $\dim M_\theta=29$ by \cref{lem:dimension}, with $k=6$. The characters of order $145$ form four orbits under $\theta\mapsto\theta^2$, as $2$ has order $28$ modulo $145$, and $\langle17\rangle\subset\langle2\rangle$ as $2^7\equiv-17$ and $2^{14}\equiv-1$; they are the orbits of $\theta_0^b$, $b=1,3,7,11$, for the character $\theta_0$ of order $145$ of the deposited programs \cite{Record}. By \cref{lem:conjugate}(b), $F$ maps $X_\theta$ onto $X_{\theta^2}$ and commutes with $E^7$, so the cycle lengths of $E^7$ on $X_\theta$ depend only on the orbit of $\theta$. For each $\theta$ of order $145$ we find that the reductions of the $29$ eigensystems of $M_\theta$ have pairwise distinct restrictions to $S=\{3,5\}$, and, by \cref{lem:reading}, that the cycles of $E^7$ on $X_\theta$ have lengths $1,2,3,10,13$; $2,4,9,14$; $1,10,18$; and $2,2,25$ for $b=1,3,7,11$. The odd lengths $s=1,3,13,9,25$ give $n=7,21,91,63,175$.
\item $d=5$. Then $N=1$ and $\dim M_\theta=29$. We find that the characteristic polynomial of $C=T_1(3)$ on $M_\theta$ is irreducible modulo~$2$. By \cref{lem:reading5}(b), with $t=29$, $E$ is a cycle of length $29$ on $X_\theta$, and $n=29$.
\end{itemize}

\emph{$\ell=11$.} Here $\ell\equiv3\pmod8$ and $\ell^2+1=2\cdot61$. Take $d=61$. The group $(\Z/61\Z)^\times$ is cyclic of order $60$, generated by $2$, with $\langle11\rangle$ its subgroup of order $4$, and $2^7\cdot12\equiv11\pmod{61}$; so the image of $12$ in the quotient by $\langle11\rangle$, cyclic of order $15$, is that of $2^{-7}$, and $N=15$. We find that $\dim M_\theta=5$, that the five eigensystems have pairwise distinct restrictions to $S=\{3,5\}$, all with $a_3\ne0$, and, by \cref{lem:reading}, that $E^{15}$ fixes three of them. With $s=1$, $n=15$. As $2$ has order $60$ modulo $61$, $61\nmid2^{15}-1$, and condition~\ref{im:trace} holds, as $\tr\rhobar(\Frob_3)=a_3\ne0$.

\emph{$\ell=19$.} Here $\ell\equiv3\pmod8$ and $\ell^2+1=2\cdot181$. Take $d=181$. The group $(\Z/181\Z)^\times$ is cyclic of order $180$, generated by $2$, with $\langle19\rangle$ its subgroup of order $4$, and $2^{22}\cdot20\equiv1\pmod{181}$; so the image of $20$ in the quotient by $\langle19\rangle$, cyclic of order $45$, is that of $2^{-22}$, and $N=45$. We find that $\dim M_\theta=45$, that the $45$ eigensystems have pairwise distinct restrictions to $S=\{3,5\}$, all with $a_3\ne0$, and, by \cref{lem:reading}, that the cycles of $E^{45}$ on $X_\theta$ have lengths $1,4,15,25$. The odd lengths $s=1,15,25$ give $n=45,675,1125$. As $2$ has even order modulo $181$ and $n$ is odd, $181\nmid2^n-1$, and condition~\ref{im:trace} holds, as $\tr\rhobar(\Frob_3)=a_3\ne0$.

\emph{$\ell=23$.} Here $\ell\equiv7\pmod8$, $\ell\equiv3\pmod5$ and $\ell^2+1=2\cdot5\cdot53$.
\begin{itemize}
\item $d=5$. Then $N=1$ and $\dim M_\theta=97$ by \cref{lem:dimension}, with $k=11$. We find that the characteristic polynomial of $C=T_1(3)$ on $M_\theta$ has, modulo~$2$, an irreducible factor of degree $57$ of multiplicity one, the other irreducible factors having degrees $1$ and $3$ and total degree $40$. By \cref{lem:reading5}(b), $E$ has a cycle of length $57$ on $X_\theta$, and $n=57$. Condition~\ref{im:quartic} holds, as $\ell\equiv7\pmod8$.
\item $d=53$. The group $(\Z/53\Z)^\times$ is cyclic of order $52$, generated by $2$, with $\langle23\rangle$ its subgroup of order $4$, and $2^6\cdot24\equiv-1\pmod{53}$; so the image of $24$ in the quotient by $\langle23\rangle$, cyclic of order $13$, is that of $2^{-6}$, and $N=13$. We find that $\dim M_\theta=96$, that the $96$ eigensystems have pairwise distinct restrictions to $S=\{3,5\}$, and, by \cref{lem:reading}, that the cycles of $E^{13}$ on $X_\theta$ have lengths $2,3,12,79$. The odd lengths $s=3,79$ give $n=39,1027$. As $2$ has even order modulo $53$ and $n$ is odd, $53\nmid2^n-1$, and condition~\ref{im:quartic} holds.
\end{itemize}

\emph{$\ell=31$.} Here $\ell\equiv7\pmod8$ and $\ell^2+1=2\cdot13\cdot37$. Take $d=37$. The group $(\Z/37\Z)^\times$ is cyclic of order $36$, generated by $2$, with $\langle31\rangle$ its subgroup of order $4$, and $1+\ell=32=2^5$; as $5$ is prime to $9$, the image of $32$ in the quotient by $\langle31\rangle$, cyclic of order $9$ and generated by that of $2$, has order $9$, and $N=9$. We find that $\dim M_\theta=320$, that the $320$ eigensystems have pairwise distinct restrictions to $S=\{3,5\}$, and, by \cref{lem:reading}, that the cycles of $E^9$ on $X_\theta$ have lengths $1,2,2,24,36,36,219$. The odd lengths $s=1,219$ give $n=9,1971$. As $2$ has even order modulo $37$ and $n$ is odd, $37\nmid2^n-1$, and condition~\ref{im:quartic} holds, as $\ell\equiv7\pmod8$.

\emph{$\ell=43$.} Here $\ell\equiv3\pmod8$, $\ell\equiv3\pmod5$ and $\ell^2+1=2\cdot5^2\cdot37$. Take $d=5$, so $N=1$. We find that the reduction modulo~$2$ of the characteristic polynomial of $T_1(3)$ on $M_\theta$ has irreducible factors of degrees $t=11,19,127$, each of multiplicity one, and that $b_3(\lambda)=a_3(\lambda)^{2^{(t+1)/2}}$ whenever $h_\theta(\lambda)\ne0$ and $a_3(\lambda)$ is a root of the factor of degree $t$. By \cref{lem:reading5}(a), $E$ has cycles of lengths $11,19,127$ on $X_\theta$, which give $n=11,19,127$. For each $t$, $a_3$ has degree $t>1$ over $\F_2$, so $\tr\rhobar(\Frob_3)\ne0$, which is condition~\ref{im:trace}.

\emph{$\ell=47$.} Here $\ell\equiv7\pmod8$, $\ell\equiv2\pmod5$ and $\ell^2+1=2\cdot5\cdot13\cdot17$. Take $d=5$, so $N=1$ and $\dim M_\theta=1693$ by \cref{lem:dimension}, with $k=46$. We find that the reduction modulo~$2$ of the characteristic polynomial of $T_1(3)$ on $M_\theta$ is the product of three distinct irreducible polynomials, of degrees $t=17,789,887$, and that $b_3(\lambda)=a_3(\lambda)^{2^{(t+1)/2}}$ whenever $h_\theta(\lambda)\ne0$ and $a_3(\lambda)$ is a root of the factor of degree $t$. By \cref{lem:reading5}(a), $E$ has cycles of lengths $17,789,887$ on $X_\theta$, which give $n=17,789,887$, and condition~\ref{im:quartic} holds.

\emph{$\ell=83$.} Here $\ell\equiv3\pmod8$ and $\ell^2+1=2\cdot5\cdot13\cdot53$. Take $d=53$. The group $(\Z/53\Z)^\times$ is cyclic of order $52$, generated by $2$, with $\langle83\rangle$ its subgroup of order $4$, and $2^6\cdot84\equiv83^3\pmod{53}$; so the image of $84$ in the quotient by $\langle83\rangle$, cyclic of order $13$, is that of $2^{-6}$, and $N=13$. We find that $\dim M_\theta=16473$, and we compute only the roots in $\F_{2^{13}}$ of the reduction modulo~$2$ of the characteristic polynomial of $T_1(3)$ on $M_\theta$: there are exactly three, each of multiplicity one, and on the eigenvector for one of them, $x\ne0$, the operator $T_2(3)$ acts by $x^{2^7}$. As in the proof of \cref{lem:reading5}(a), exactly one $\lambda\in X_\theta$ has $a_3(\lambda)=x$, and $b_3(\lambda)=x^{2^7}$. By \cref{prop:cycles}(a), $E^{13}\lambda\in X_\theta$, and as $E^{13}=F^6E$ acts on restrictions by $(a_3,b_3)\mapsto(b_3^{2^6},a_3^{2^7})$, $a_3(E^{13}\lambda)=x^{2^{13}}=x$; so $E^{13}\lambda=\lambda$. With $s=1$, $n=13$. As $2$ has even order modulo $53$, $53\nmid2^{13}-1$, and condition~\ref{im:trace} holds, as $\tr\rhobar(\Frob_3)=x\ne0$.

This proves \cref{thm:table}.

\subsection{What is missing}\label{ssec:missing}
The proof of \cref{thm:family} does not name $n$. As $F$ carries $X_\theta$ to $X_{\theta^2}$, it need not act on $X_\theta$, but $F^N=(E^N)^2$ does. For odd $s$, a cycle of $E^N$ of length $s$ is a cycle of $F^N$, and one of length $2s$ splits into two; so if $F^N$ has an odd number of cycles of length $s$ on $X_\theta$, then $E^N$ has one, which gives $\Sz(2^{Ns})$. As $s\le|X_\theta|\le\dim M_\theta$, the proof gives $n\le N\dim M_\theta$. We do not know which odd $s$ occurs; the number of $\lambda\in X_\theta$ defined over $\F_{2^N}$ has the parity of the number of fixed points of $E^N$, so $s=1$ occurs when it is odd.

\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Use of AI}
This paper and its results were produced by an AI research system that the author designed, built and directs, running on Anthropic's Claude Fable~5.2 in Claude Code and OpenAI's GPT-6.2 Astra in Codex. The author chooses the problems and prioritizes the work. Separate AI agents checked each result, and a second program confirmed the computations the proofs use, with any exceptions listed in the public deposit. The system also searched the literature and checked the citations against reliable sources. The author read the paper, reran the computations from the deposit and takes full responsibility for all of the paper's contents.

\subsection*{Data availability}
The programs and data used in this paper, with instructions for rerunning them, are deposited at Zenodo~\cite{Record}.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}